\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.12in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{etoolbox,needspace}
\usepackage[hypertexnames=false,hidelinks]{hyperref}
\hypersetup{pdftitle={Plagne's Restricted Self-Sum Conjecture for All Abelian Groups},
  pdfauthor={Qian Peng and Peiwei Wu}}
\makeatletter
\@clubpenalty\clubpenalty
\patchcmd{\@maketitle}{\vskip 2em}{\vskip .25em}{}{}
\patchcmd{\@maketitle}{\vskip 1.5em}{\vskip .7em}{}{}
\patchcmd{\@maketitle}{\vskip 1em}{\vskip .5em}{}{}
\patchcmd{\@maketitle}{\vskip 1.5em}{\vskip .5em}{}{}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\DeclareMathOperator{\stab}{Stab}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}

\title{Plagne's Restricted Self-Sum Conjecture\\for All Abelian Groups}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}
  \and Peiwei Wu}
\date{December 30, 2026}

\begin{document}
\maketitle

\begin{abstract}
For every finite nonempty subset $A$ of an abelian group $G$, we prove
that sums of two distinct elements of $A$ take at least $\mu_G(|A|)-2$
values, where $\mu_G(m)$ is the least size of $C+C$ over the $m$-element
subsets of $G$. This proves the self-sum form of Plagne's conjecture
with the best possible constant. Deleting the diagonal can remove more
than two sums from $A+A$. We compare the contributions of pairs of
fibres with the ordinary minimum for columns of the same total mass.
We determine this minimum for every positive integer cap and prove
the restricted comparison for cap one and every cap at least three.
On a quotient of odd order, three reflections control the losses at
the cap. On a quotient of even order, the period of a mixed sum leaves at
most two levels to count separately. We also determine the restricted
two-set minimum for prescribed positive sizes $r,s$ in a finite abelian group
of order $n$ whenever $r+s\ge n$. At equality, restriction lowers
$n-\gcd(r,s)$ precisely when $\gcd(r,s)$ divides the number of elements
killed by two.
\end{abstract}

\section{Introduction}

Groups are abelian and written additively. Prescribed sizes are
positive integers at most $|G|$. For a finite set $A\subseteq G$ let
\[
 S(A)=2^{\wedge}A=A\mathbin{\widehat{+}}A
     =\{a+a':a,a'\in A,\ a\ne a'\}.
\]
The ordinary and restricted self-sum minima are
\[
 \mu_G(m)=\min_{|C|=m}|C+C|,\qquad
 \widehat{\mu}_G(m)=\min_{|C|=m}|S(C)|,
\]
which exist by well-ordering even when $G$ is infinite.

Write $C_n=\Z/n\Z$. In $C_7$ the triples $\{0,1,2\}$ and $\{0,1,3\}$
each give three restricted sums, but five and six ordinary sums,
respectively. By Cauchy--Davenport $\mu_{C_7}(3)=5$. The first
triple shows sharpness, while the second loses three sums.

\begin{theorem}[Plagne's self-sum bound]\label{thm:main}
For every abelian group $G$ and every finite nonempty set $A\subseteq G$
of cardinality $m$,
\[
                         |S(A)|\ge \mu_G(m)-2.
\]
\end{theorem}

\begin{corollary}[Comparison of minima]\label{cor:min}
For every such $G$ and $m$ one has
$\mu_G(m)-2\le\widehat{\mu}_G(m)\le\mu_G(m)$.
\end{corollary}
\begin{proof}
Minimizing over $A$ gives the lower bound. An ordinary minimizer $C$
gives the upper bound since $S(C)\subseteq C+C$.
\end{proof}

For finite groups the bound already follows from Wang's odd-order
inequality \cite[Proposition~6.1]{Wang} and the index-two reduction of
\texttt{wispiANt} \cite{WispiPlagne}. Our proof uses a weighted
comparison independent of Wang's inequality.

Plagne \cite[Conjecture~6]{PlagneII} considered two independently
chosen sets $X,Y$ of sizes $r,s$. He conjectured that excluding
equal summands lowers the minimum of $|X+Y|$ by at most two.
For $r=s=m$ the ordinary minimum is $\mu_G(m)$, even with independent
choices. Restricting the competitors to $X=Y$ gives the self-sum
problem recorded by Bajnok \cite[preprint, Conjecture~11]{BajnokCyclic}
and discussed in \cite[preprint, p.~6]{BajnokOpen}.

For finite $G$ of order $n$, let $\xi_G(r,s)$ be the minimum of
$|X\mathbin{\widehat{+}}Y|$ for independent choices, and put
$G[2]=\{x\in G:2x=0\}$. When $r+s>n$ at most two sums can be missing.
When $r+s=n$, restriction lowers the ordinary minimum $n-D$ precisely
when $D=\gcd(r,s)$ divides $|G[2]|$. To decide when the drop is two,
we follow the same omissions in several pairs of cosets, since a
single pair may have a larger common divisor. Sections~\ref{sec:pair}
and~\ref{sec:boundary} give the exact minima in these two ranges.
The general two-set problem below the threshold lies outside our scope.

\subsection*{A comparison for columns}

The cosets of a subgroup of prime order $p$ cut $A$ into fibres.
Two different nonempty fibres of sizes $a,b$ give at least
$\min(p,a+b-1)$ sums. A fibre of size $a\ge2$ gives at least
$\min(p,2a-3)$ restricted sums. Several pairs may contribute to
the same coset. How much can we recover by keeping only the largest
lower bound in each coset?

Let $Q$ be a finite abelian group of order $q$. We now allow any
positive integer cap $p$. A profile $w$ on $Q$ has integer heights
$0\le w_i\le p$ and mass $m=\sum_{i\in Q}w_i>0$. For $k\in Q$ let
\begin{equation}\label{eq:b}
\begin{aligned}
 o(k)&=\min\bigl(p,\max_{i+j=k}^{*}(w_i+w_j-1)\bigr),\\
 b(k)&=\min\bigl(p,\max_{i+j=k}^{*}
               (w_i+w_j-1-2\mathbf{1}_{i=j})\bigr).
\end{aligned}
\end{equation}
The starred maximum includes zero and uses only positive input
heights. Put $O(w)=\sum_k o(k)$ and $B(w)=\sum_k b(k)$.

For odd $q$ and $p\ge3$, each input level above the second reaches
its own output level. The centres of two distinct losses at level
two give a sum at level three. At the cap we use a composition of
three reflections. For even $q$, a split at index two gives a mixed
sum with no diagonal restriction. Its period leaves at most two
levels to count, possibly in the same column.

\Needspace{11\baselineskip}
\begin{theorem}[Weighted comparison]\label{prop:weights}
Let $Q$ be a finite abelian group of order $q$, $p$ a positive
integer and $1\le m\le pq$. For the profiles of mass $m$ on $Q$,
\begin{equation}\label{eq:cost}
 \min_w O(w)=M_p(q,m):=
 \min_{\substack{e\mid q\\ d\in\{e,pe\}}}
 d\bigl(2\ceil{m/d}-1\bigr).
\end{equation}
For $p=1$ or $p\ge3$, every such profile satisfies
\begin{equation}\label{eq:weighted}
                       B(w)\ge M_p(q,m)-2 .
\end{equation}
\end{theorem}

The columns $\{i\}\times\{0,\ldots,w_i-1\}$ in $Q\times C_p$ have
ordinary sum of height $o(k)$ over $k$. The restricted count may
exceed $b(k)$. For $w=(2,1,1)$ on $C_3$ with $p=3$, the two singleton
columns give second coordinate $0$ over zero and the first column
gives $1$, yet $b(0)=1$.

Cap one gives the finite self-sum bound. For prime $p$ the allowed
$d$ exhaust the divisors of $pq$. For composite $p$ the distinction
matters even on a one-point group. At $p=6$ and $m=3$ we have
$O(w)=5$ and $B(w)=3$, whereas $\mu_{C_6}(3)=3$. Only the separate
argument for cap two assumes Wang's inequality in odd order.

\subsection*{The earlier deduction for finite groups}

For finite nonempty subsets $X,Y$ of an abelian group, Wang
\cite[Theorem~1.1]{Wang} proves
\begin{equation}\label{eq:wang}
 |X\mathbin{\widehat{+}}Y|\ge |X|+|Y|-2-
                \min_{z\in X+Y}|X\cap(z-Y)| ,
\end{equation}
where the minimum is taken over the ordered representation counts
in the ordinary sumset. Wang identifies this inequality with
Conjecture~4.1 of Lev's 2005 survey. It implies Lev's earlier
conjecture \cite[Conjecture~2]{Lev}, since a sum lost on restriction
has at most $|G[2]|$ representations.

Wang's Proposition~6.1 gives \eqref{eq:wang} for finite groups of
odd order. There doubling is injective, so a sum lost from
$A+A$ has exactly one ordered representation. Thus either
$|S(A)|\ge2m-3$ or $S(A)=A+A$, and $\mu_G(m)\le2m-1$ suffices
in the first case. The index-two argument in \cite{WispiPlagne}
extends the comparison to every finite abelian group. Its hypothesis
asks for the bound at each $z\in X+Y$, equivalently at a sum of
least multiplicity when both sets are nonempty. For empty inputs
the pointwise condition is vacuous. The same work proves the
comparison unconditionally for groups with cyclic odd part.

\subsection*{A sharp example in a cyclic group}

For $3\le m\le n$, Bajnok \cite[preprint, Conjecture~9]{BajnokCyclic}
predicted $\min\{\mu_{C_n}(m),2m-4\}$ if $n,m$ are both even or if
$2m-2\mid n$ and $m-1$ is not a power of two, and
$\min\{\mu_{C_n}(m),2m-3\}$ otherwise. In his survey
\cite[preprint, Theorem~8 and Problem~9]{BajnokWalk} the theorem
gives the upper bound and the problem asks for equality.

Romman \cite{Romman} disproved the prediction using $H=37C_{444}$
and Bajnok's set $C_1$ \cite[preprint, p.~4]{BajnokCyclic},
here denoted by $J$. His example is
\[
 A=H\cup\{1+37j:j\in J\},\qquad
 J=\{0,1,4,5,6,9,10\}\subset C_{12}.
\]
Each sum in $H$ has twelve ordered representations in $H+H$, at
most two diagonal. Mixed sums fill $1+H$. In $2+H$ direct addition
gives $J+J=C_{12}$ and $S(J)=C_{12}\setminus\{0,8\}$. Thus
$|A|=19$, $|A+A|=36$ and $|S(A)|=34$. In the ordinary divisor
formula the divisors $1,2,3,4,6,12$ cost $37,38,39,36,42,36$,
and every larger divisor costs at least $37$. Since $19$ is odd
and $36\nmid444$,
\[
 34=|S(A)|<35=\min\{\mu_{C_{444}}(19),2\cdot19-3\},
 \qquad 34=\mu_{C_{444}}(19)-2.
\]
Theorem~\ref{thm:main} thus proves optimality directly. The corrected
cyclic formula of \texttt{wispiANt} \cite{WispiCyclic} uses $2m-4$
precisely when $2m-2$ is an odd multiple of an even divisor of $n$
that equals two or has an odd prime factor. Here that divisor is $12$.

\section{Ordinary sums and prime-order estimates}\label{sec:ordinary}

By the structure theorem for finitely generated abelian groups
\cite[Section~5.2, Theorem~3]{DummitFoote}, a finite group has a
subgroup of every order dividing its order. In a product of cyclic
prime-power groups one distributes each desired exponent among the
corresponding factors and takes the product of the resulting subgroups.

For a set $V$ write $\stab(V)=\{g:g+V=V\}$. The period
$H=\stab(B+C)$ of the sum of two nonempty finite sets is finite,
since a translate of $H$ lies in $B+C$. The periodic alternative
in Kneser's density theorem \cite[pp.~461--463]{Kneser53} has a
group form \cite[Satz~1, pp.~88--89]{Kneser56}. With counting measure
on $G/H$, the images of $B,C$ have aperiodic sum. The exceptional
subgroup in Satz~1 can therefore only be trivial, giving
\begin{equation}\label{eq:kneser}
                 |B+C|\ge |B+H|+|C+H|-|H|.
\end{equation}

\begin{lemma}[Representations]\label{lem:reps}
Each $k\in B+C$ has at least $|B|+|C|-|B+C|$ ordered representations
in $B\times C$. In particular, a unique representation implies
$|B+C|\ge |B|+|C|-1$.
\end{lemma}
\begin{proof}
For $k=b+c$, exactly $|H|$ pairs in $(b+H)\times(c+H)$ sum to $k$,
each coordinate determining the other. Passing to $B\times C$
loses at most $(|B+H|-|B|)+(|C+H|-|C|)$ pairs. The result follows
from \eqref{eq:kneser}.
\end{proof}

\begin{proposition}[Ordinary minimum]\label{prop:ordinary}
If $|G|=n$ is finite and $1\le m\le n$, then
\begin{equation}\label{eq:formula}
 \mu_G(m)=M(n,m),\qquad
 M(n,m)=\min_{d\mid n}d\bigl(2\ceil{m/d}-1\bigr).
\end{equation}
\end{proposition}
\begin{proof}
The ordinary two-set formula of Eliahou, Kervaire and Plagne
\cite[Sections~1--3]{EKP}, also given in \cite[p.~28, (1)]{PlagneI},
has this value at equal sizes. Their construction allows the same
initial segment in the quotient for both sets. We give a direct
proof for identical inputs. For an $m$-set $C$ the cosets of
$\stab(C+C)$ meeting $C$ cover at least $d\ceil{m/d}$ points, where $d=|\stab(C+C)|$. Thus \eqref{eq:kneser} gives the
lower bound.

To realize a divisor cost we need a $j$-set with at most $2j-1$
sums in any quotient of order $N\ge j$. We argue by induction on
$N$, the case $N=1$ being immediate. For $N>1$ let $H$ have prime
index and order $h$, with $g+H$ generating the quotient by $H$.
Writing $s=\lfloor(j-1)/h\rfloor$ leaves $r=j-sh$ between $1$ and
$h$. The first $s$ cosets $ig+H$, $0\le i<s$, together with a
translate in $sg+H$ of an inductively chosen $r$-set in $H$, give
the desired set. Sums involving an earlier coset use at most $2sh$
positions, since their indices lie between $0$ and $2s-1$ before
reduction. The last part adds at most $2r-1$ sums.

For $d\mid n$ the quotient by a subgroup of order $d$ admits this
construction with $j=\ceil{m/d}$. The inverse image contains at
least $m$ points, and any $m$ of them have sums in at most $2j-1$
cosets. Minimization over $d$ proves the formula.
\end{proof}

The same stabilizer bound for two $m$-sets proves the asserted
agreement of the ordinary minima. The restricted estimate below
is the two-summand case of the theorem of Dias da Silva and
Hamidoune \cite{DiasHamidoune}. K\'arolyi \cite{Karolyi} proved
the corresponding bound for finite abelian groups of order greater
than one, with $p$ replaced by the least prime divisor of the order.

\begin{lemma}[Prime fibres]\label{lem:prime}
For nonempty subsets $B,C$ of the field $\Fp$ of prime order $p$,
\[
 |B+C|\ge\min(p,|B|+|C|-1),\qquad
 |S(B)|\ge\min(p,2|B|-3).
\]
\end{lemma}
\begin{proof}
The first bound follows from \eqref{eq:kneser}, since the stabilizer
is trivial or the sum is full. For the second we use the polynomial
method of Alon, Nathanson and Ruzsa \cite{ANR}, with the coefficient
calculation included here. Let $u=|B|$. The case $u=1$ is immediate.
If $2u-3\ge p$,
then $|B\cap(k-B)|\ge 2u-p\ge3$ for every $k$. Here $p$ is odd,
so at most one of these representations is diagonal.

Suppose $u\ge2$ and $2u-3<p$. If $|S(B)|\le 2u-4$, a set $T$ of
$2u-4$ residues contains $S(B)$. The polynomial
\[
 P(X,Y)=(X-Y)\prod_{t\in T}(X+Y-t)
\]
vanishes on $B\times B'$ for any $(u-1)$-element subset $B'$ of $B$.
Yet its coefficient of $X^{u-1}Y^{u-2}$ is
\[
 \binom{2u-4}{u-2}-\binom{2u-4}{u-1}
     =\frac{1}{u-1}\binom{2u-4}{u-2}\ne0\quad\text{in }\Fp.
\]
Here $2u-4<p$ and $1\le u-1<p$. On a grid $I\times J$ with
$|I|=a+1$, $|J|=b+1$,
the coefficient of $X^aY^b$ in a polynomial $P$ of total degree at
most $a+b$ equals
\[
 \sum_{i\in I,\ j\in J}
 \frac{P(i,j)}
 {\displaystyle\prod_{i'\in I\setminus\{i\}}(i-i')
  \prod_{j'\in J\setminus\{j\}}(j-j')}.
\]
Indeed, for any polynomial $R$ of degree at most $a$ the identity
\[
 R(X)=\sum_{i\in I} R(i)
        \prod_{i'\in I\setminus\{i\}}\frac{X-i'}{i-i'}
\]
holds because the two sides have degree at most $a$ and agree at all
$a+1$ nodes. Comparing coefficients of $X^a$ and using the
corresponding identity in $Y$ shows that the grid sum takes
the value one on $X^aY^b$. Every other monomial in the degree
range has an exponent too small in at least one variable, so
that variable alone gives zero. This proves the identity and
contradicts the vanishing on $B\times B'$.
\end{proof}

\section{Columns and their periods}\label{sec:weighted}

For a profile $w$ on $Q$, let $A(w)\subseteq Q\times C_p$ be the
union of its columns. The sum of any two such sets is again a union
of initial intervals in the columns. We call the points of a column
of height $l$ its levels $1,\ldots,l$, numbered from the bottom.

\begin{lemma}[Periods of columns]\label{lem:period}
Let $D$ be the stabilizer of a nonempty sum $A(w)+A(w')$.
There is a subgroup $K\le Q$ such that either $D=K\times C_p$ or
$D=K\times\{0\}$. In the first case adding $D$ to $A(w)$ fills
all columns in every occupied $K$-coset. In the second it replaces
the heights in each $K$-coset by their maximum.
\end{lemma}
\begin{proof}
Let $K$ be the projection of $D$ to $Q$. If every occupied output
column is full, $D$ contains the vertical group, so $D=K\times C_p$.
Otherwise a period takes a nonempty proper initial interval to one
of the same length. Its first point, uniquely characterized by the
absence of its predecessor, must go to the first point. The vertical
component therefore vanishes. Taking the union of the translates
of each input column gives the two descriptions.
\end{proof}

\begin{proof}[Proof of \eqref{eq:cost}]
By Lemma~\ref{lem:period} the period $D$ of $A(w)+A(w)$ has one
of the two allowed orders $d$. Since $|A(w)+D|\ge d\ceil{m/d}$,
Kneser's theorem gives the lower bound.

For $K\le Q$ of order $e\mid q$, it suffices to reach mass at
least $m$, since decreasing heights cannot increase $O(w)$.
For $d=pe$ the full columns over the preimage of a $\ceil{m/d}$-set
in $Q/K$ with at most $2\ceil{m/d}-1$ sums suffice by
Proposition~\ref{prop:ordinary}. For $d=e$ write
$\ceil{m/e}=t|Q/K|+s$ with $1\le s\le|Q/K|$, so $0\le t<p$.
A constant height $t$ on $Q/K$, increased by one on an $s$-set $R$
with at most $2s-1$ sums, gives output height at most $2t$ off
$R+R$ and at most $2t+1$ everywhere. Pullback to $Q$ thus costs
at most $e(2t|Q/K|+2s-1)=e(2\ceil{m/e}-1)$.
\end{proof}

We use $M_1(q,m)=M(q,m)$ and monotonicity in $m$. If $e\mid q$ and
$d\in\{e,pe\}$, put $J_d(v)=M(e,v)$ when $d=e$ and
$J_d(v)=M_p(e,v)$ when $d=pe$. The period determines the type
even if the same integer admits both descriptions. If $d\mid a$,
$a\ge0$, $1\le v\le d$ and
$m\le a+v$, then
\begin{equation}\label{eq:shift}
                         M_p(q,m)\le 2a+J_d(v).
\end{equation}
Every divisor in $J_d$ is allowed on the left and divides $a$.
Increasing the argument from $v$ to $a+v$ adds exactly $2a$ to
its cost, which is nondecreasing. We also use, for $e\mid q$ and $m\le ex$,
\begin{equation}\label{eq:scale}
                 M_p(q,m)\le eM_p(q/e,x)\qquad(1\le x\le pq/e).
\end{equation}
This follows by multiplying the chosen divisor by $e$. Likewise
$M_p(q,m)\le peM(q/e,x)$ if $m\le pex$ and $1\le x\le q/e$.

\subsection{The induction}

We prove \eqref{eq:weighted} for $p=1$ and $p\ge3$ by strong
induction on $n=pq$. The case $n=1$ is immediate. At fixed $n$
we first prove the cases $p\ge3$, using levels through
Section~\ref{sec:low} for odd $q$ and the index-two argument of
Section~\ref{sec:even} for even $q$. The latter also handles $p=1$
for even $n$. For odd $n>1$ we postpone cap one because it uses
an odd prime cap at the \emph{same} $n$.

Indeed, let $P$ have prime order $p$ in a group $G$ of odd order
$n>1$. With $Q=G/P$ and representatives $s(i)$, a nonempty set
$A\subseteq G$ has fibres $A\cap(s(i)+P)=s(i)+A_i$ of heights
$w_i=|A_i|$. Identifying $P$ with the additive group of $\Fp$,
the contribution of $i+j=k$ relative to $s(k)$ is the translate
by $s(i)+s(j)-s(k)$ of $A_i+A_j$ for $i\ne j$ or $S(A_i)$ for
$i=j$. Lemma~\ref{lem:prime} bounds the union from below by $b(k)$.
Since $p$ is prime, $M_p(n/p,m)=M(n,m)$. Summing over $k$ now
gives the cap-one assertion from the prime-cap assertion.

\begin{remark}[Choice of representatives]
Only the largest individual lower bound in a coset enters
\eqref{eq:b}. The translations for different pairs may differ.
In particular, we need no splitting of the extension $G$ of $Q$ by $P$.
\end{remark}

\subsection{Input and output levels for odd \texorpdfstring{$q$}{q}}

Suppose $q$ is odd and $p\ge3$. Doubling is bijective on $Q$ and
its quotients, so each reflection $i\mapsto k-i$ has exactly one
fixed point. To compare $B(w)$ with the cost $2m-1$ of divisor
one, we count the deficit $E=2m-B(w)$ level by level. A large
deficit will force us to consider other divisors.

For $1\le j\le p$ put
\[
 X_j=\{i:w_i\ge j\},\quad x_j=|X_j|,\qquad
 F_j=\{k:b(k)\ge j\},\quad f_j=|F_j|.
\]
Write $r=\max_i w_i$, $X=X_1$, $x=|X|$, $U=X+X$, $u=|U|$, and set
\[
 L=\min_{k\in U}b(k),\qquad t=2x-u,\qquad
 E=2m-\sum_k b(k)=2\sum_{j=1}^p x_j-\sum_{j=1}^p f_j .
\]
Suppose \eqref{eq:weighted} fails. The divisor $1$ gives
\begin{equation}\label{eq:failure}
                B(w)\le M_p(q,m)-3\le 2m-4,\qquad E\ge4 .
\end{equation}
If $r=1$, then $B(w)=|S(X)|$ and cap one at order $q<n$ suffices,
since $M_p(q,x)\le M(q,x)$. If $L=p$, then $m\le px$ and
$B(w)=pu\ge pM(q,x)\ge M_p(q,m)$. Hence $r\ge2$ and $L<p$.

\begin{lemma}[Cosets at a level]\label{lem:level}
For $\varnothing\ne Y\subseteq X$ put $V=X+Y$, $D=\stab(V)$ and
$d=|D|$. Define integers $\ell,c,\alpha,\beta$ by
\[
 |Y+D|=\ell d,\qquad |X+D|=(\ell+c)d,\qquad
 \alpha=(\ell+c)d-x,\qquad \beta=\ell d-|Y|.
\]
Thus $\ell\ge1$, $c\ge0$, and $\alpha,\beta$ count the missing
positions of $X,Y$ in their respective occupied cosets. Write
$T=x-|Y|=cd-\alpha+\beta$. Then
\begin{align}
 |V|&=(2\ell+c-1)d+\eta,\qquad \eta\in d\Z_{\ge0},\label{eq:eta}\\
 |V|-2|Y|&\ge(c-1)d+2\beta=T-d+\alpha+\beta.\label{eq:excess}
\end{align}
If $V\subsetneq U$, then $c\ge1$. Let $g$ count the $D$-cosets
meeting $U\setminus V$. In this case
\begin{equation}\label{eq:g}
              t\le(c-1)d-(g-2)(d-\alpha)-\eta .
\end{equation}
\end{lemma}
\begin{proof}
Kneser's theorem gives \eqref{eq:eta} since $V$ is a union of
$D$-cosets. Subtraction gives \eqref{eq:excess}. If $c=0$, then
$Y+D=X+D$ and $U\subseteq X+(Y+D)=V$. Each coset meeting
$U\setminus V$ is disjoint from $V$. Fixing one summand of a
representation and varying the other in its occupied coset gives
at least $d-\alpha$ points of $U$ there. Substitution of
$u\ge|V|+g(d-\alpha)$ and $x=(\ell+c)d-\alpha$ in $t=2x-u$
gives \eqref{eq:g}.
\end{proof}

For $3\le j\le r$ put $V_j=X+X_j$. Then $V_j\subseteq F_j$, since
a repeated index of weight at least $j$ contributes at least
$2j-3\ge j$ before truncation. For $\max(3,L+1)\le j\le r$ a
minimum output lies outside $F_j$. Thus $V_j\subsetneq U$, and
Lemma~\ref{lem:level} with $Y=X_j$ gives
\begin{equation}\label{eq:delta}
 \delta_j:=f_j-2x_j\ge (c-1)d+2\beta\ge0.
\end{equation}
Whenever several levels occur together, subscripts on the parameters
of Lemma~\ref{lem:level} specify the level used. One more contribution
will be useful. If $2\le r<p$, then
\begin{equation}\label{eq:extra}
                         f_{r+1}\ge x_r-1 .
\end{equation}
Indeed, one fixed member of $X_r$ gives $x_r-1$ distinct sums
with its other members, each reaching $2r-1\ge r+1$ before truncation.

\subsection{Maximum weight two}

Suppose $r=2$. Put $Y=X_2$, $y=|Y|$, $V=X+Y$ and $v=|V|$.
We have $V\subseteq F_1$, $F_2\subseteq V$ and
$f_2=v-z$ with $0\le z\le y$. Each element of $V\setminus F_2$
has only a diagonal representation in $X\times Y$, necessarily
unique by bijectivity of doubling. Also $F_3$ contains $S(Y)$,
so $f_3\ge y-1$ by fixing one summand. If $v\ge x+y-1$, then
\[
 E\le 2(x+y)-2v+z-(y-1)\le3,
\]
contrary to \eqref{eq:failure}. Otherwise Lemma~\ref{lem:reps} gives
$z=0$. With the parameters of Lemma~\ref{lem:level}, if $\ell\ge2$,
then
\[
 E\le 2(d-\alpha-\beta)-(\ell d-\beta-1)\le1.
\]
If $\ell=1$, a translate of $Y$ lies in $D$. Cap one at order
$d\le q<n$ gives $|S(Y)|\ge M(d,y)-2$, since translation
preserves the count. As $v\ge x$ and $d\mid v$, \eqref{eq:shift}
with $a=v$ gives
\[
 \sum_k b(k)\ge2v+M(d,y)-2\ge M_p(q,x+y)-2.
\]
This rules out $r=2$. In the rest of the odd-order argument $r\ge3$.

\section{Reflection and the highest input level}\label{sec:reflection}

Assume $q$ odd, $p\ge3$, $r\ge3$ and $L<p$ as above. At a
minimum output the heights of two positive inputs paired by
reflection add up to at most $L+1$, with a possible extra two at
the fixed point. We use this first on cosets, then on individual indices.

\subsection{A single coset left to count}

\begin{lemma}[Descent to one coset]\label{lem:descent}
Suppose $r=p$ and use the parameters of Lemma~\ref{lem:level} for
$Y=X_r$. If $g=1$ and either $\eta=0$ or $c=1$, then
\eqref{eq:weighted} holds.
\end{lemma}
\begin{proof}
Every point of $V_r$ has height $p$. Fix $k\in U$ of height $L<p$.
Thus $k+D$ is the only coset meeting $U$ outside $V_r$. Of the
$\ell+c$ cosets meeting $X$, exactly $c$ are disjoint from $X_r$.
In $Q/D$, every representation of $k+D$ by two occupied cosets
uses only these $c$ cosets. Indeed, if one met $X_r$, the sum
coset would meet the $D$-periodic set $V_r$ and hence lie in it.

We claim that reflection about this output, $I\mapsto(k+D)-I$ in
$Q/D$, permutes the $c$ cosets. For $c=1$ this follows from the
existence of a representation. For $\eta=0$ the image of $U$ has
size $(2\ell+c-1)+1=2\ell+c$. Lemma~\ref{lem:reps} in $Q/D$ gives
at least $2(\ell+c)-(2\ell+c)=c$ ordered representations.
Each first coset determines the second, proving the claim.

Call $\sum_{i\in I} w_i$ the mass in a coset $I$. Two different
cosets paired by this reflection have combined mass at most $pd$.
In fact $i\mapsto k-i$ pairs their positions. If both weights are
positive they sum to at most $L+1\le p$ by \eqref{eq:b}, and if one
is zero the same bound $p$ is automatic. There is at most one
self-paired coset, since $Q/D$ has odd order.

If $c$ is even, there is no fixed coset among the $c$. Hence
$m\le(\ell+c/2)pd$. The divisor $pd$ gives
\[
 M_p(q,m)\le(2\ell+c-1)pd\le p|V_r|.
\]
If $c$ is odd, let $W$ be the unique fixed coset and put
\[
 a=\bigl(\ell+(c-1)/2\bigr)pd,\qquad v=\sum_{i\in W}w_i.
\]
Then $1\le v\le pd$, $m\le a+v$, and the contribution from $V_r$
is at least $2a$. Write $W=i_0+D$ for a representative $i_0\in Q$.
The weights $w_{i_0+i}$ for $i\in D$ define a profile on $D$.
Its outputs, translated by $2i_0$, lie in $k+D$, and their heights
are bounded above by the original heights there. Since $V_r$ is
nonempty and proper in $U$, $D$ is proper in $Q$. The weighted
induction hypothesis at order $pd<n$ and \eqref{eq:shift} now give
\[
 \sum_k b(k)\ge 2a+M_p(d,v)-2\ge M_p(q,m)-2. \qedhere
\]
\end{proof}

\begin{remark}[Why the divisor matters]
Take $Q=C_{15}$ and $p=5$. Assign weights $5,2,0$ according as the
index is $0,1,2$ modulo $3$. Then $m=35$ and the three output
heights, in the same order, are $5,5,3$. Their total over $Q$ is
$65=M(75,35)$, below $2m-3=67$. The two classes of height five
constitute $V_5$. The remaining class comes from adding the class
of weight two to itself, as in Lemma~\ref{lem:descent}.
\end{remark}

A large $t$ forces many representations of each output, yet an
output outside $V_r$ can use only indices of weight less than $r$.
The next criterion exploits this conflict.

\begin{lemma}[Criterion at the highest level]\label{lem:top}
Suppose $r>L$, and put $J=x_r-1$ if $r<p$ and $J=0$ if $r=p$.
The bound
\begin{equation}\label{eq:criterion}
                      E\le t+2-\delta_r-J
\end{equation}
is incompatible with \eqref{eq:failure}.
\end{lemma}
\begin{proof}
With the notation of Lemma~\ref{lem:level} for $Y=X_r$,
\eqref{eq:failure} and \eqref{eq:criterion} give
$\delta_r+J\le t-2$. For $k\in U\setminus V_r$ none of its
representations in $X+X$ uses an index in $X_r$, whereas
Lemma~\ref{lem:reps} gives at least $t$ representations. Hence
\[
 (c-1)d+2\beta\le\delta_r\le t-2,\qquad
 t\le x-x_r=cd-\alpha+\beta .
\]
Thus $\alpha+\beta\le d-2$. If $g\ge2$, \eqref{eq:g} yields
$t\le(c-1)d$, which is impossible. With $g=1$ the same bound
\eqref{eq:g} reads $t\le cd-\alpha-\eta$. A positive $\eta$ would
be at least $d$, again impossible. Thus $\eta=0$.

If $r<p$, use $x_r=\ell d-\beta$ in \eqref{eq:criterion} to get
\[
 E\le cd-\alpha+2-(c-1)d-2\beta-(\ell d-\beta-1)
   =(1-\ell)d+3-\alpha-\beta\le3 .
\]
Thus $r=p$ and Lemma~\ref{lem:descent} contradicts
\eqref{eq:failure}.
\end{proof}

\subsection{Minimum height at least two}

Let $L\ge2$. Choose any $k\in U$ of height $L$ and put
$P=X\cap(k-X)$, $\rho=|P|$. Lemma~\ref{lem:reps} gives $\rho\ge t$.
In $P$, two distinct indices interchanged by $i\mapsto k-i$ have
weight sum at most $L+1$. At the possible fixed index we have
$2w_i\le L+3$. In particular all weights in $P$ are at most $L$,
using integrality when $L=2$. Consequently
\[
 2\sum_i\min(w_i,L)\le 2L(x-\rho)+(L+1)\rho+2 .
\]
Each of the first $L$ output levels has size $u$. Subtracting
$Lu$ leaves $Lt-(L-1)\rho+2$ on the right. The higher levels give
\begin{equation}\label{eq:trunc}
 E\le t+2-(L-1)(\rho-t)
     -\sum_{L<j\le r}\delta_j
     -\sum_{\max(L,r)<j\le p} f_j .
\end{equation}
Empty sums are zero. In particular $t\ge2$ by \eqref{eq:failure}
and \eqref{eq:delta}. For $L<r$, \eqref{eq:trunc} and
\eqref{eq:extra} imply \eqref{eq:criterion}, so
Lemma~\ref{lem:top} settles this case.

\subsection{Minimum height at least the maximum weight}

At the last available level we will need the following obstruction.
It will also explain why two sufficiently large sets cannot miss
three sums in Section~\ref{sec:pair}.

\begin{lemma}[Three reflections]\label{lem:three}
Let $W$ be a coset of a finite subgroup of odd order and
$f:W\to\mathbb R$. At most two $a\in W$ can satisfy
\[
               f(a)=1,\qquad f(2a-i)=-f(i)\quad(i\in W,\ i\ne a).
\]
\end{lemma}
\begin{proof}
Let $R_a(i)=2a-i$. For three distinct such centres $a,b,c$ the
products $R_cR_bR_a$ and $R_aR_bR_c$ both send $i$ to
$2(a-b+c)-i$. Starting at $a$, the first
composition gives successive values $1,-1,1$ of $f$, since a point
of value $-1$ cannot be a centre. The second gives $-1,1,-1$,
since $R_b R_c(a)=a+2(b-c)\ne a$. This is impossible.
\end{proof}

It remains in this section to consider $L\ge r$. Let $H=\stab(U)$,
$h=|H|$, $|X+H|=Kh$, and $a=Kh-x$. Since $u<2x\le2Kh$, Kneser's
theorem and divisibility by $h$ give
\[
                    u=(2K-1)h,\qquad t=h-2a .
\]
If $k+H$ has a representation by two distinct occupied $H$-cosets,
then each order of this pair yields at least $h-a$ representations
of $k$. This follows by reflecting one coset onto the other, as
there are at most $a$ missing positions in the two together.
Thus $\rho\ge2(h-a)=t+h$. Equation~\eqref{eq:trunc} would give
$E\le t+2-(L-1)h\le2$. Hence the only representation modulo $H$
uses one self-paired coset $W$ twice.

On $W$ the reflection $i\mapsto k-i$ now pairs even the positions
of weight zero. A nonfixed pair still has weight sum at most
$L+1$, since $r\le L$. Therefore
\begin{equation}\label{eq:mass}
                 2\sum_{i\in W}w_i\le (L+1)h+2 .
\end{equation}
In the other $K-1$ occupied cosets write the total mass as
$L(K-1)h-F$, with $F\ge0$. At least $(K-1)h-F$ positions there
have weight $L$. By fixing one of them and adding the others we
obtain at least $(K-1)h-F-1$ outputs above level $L$, since
$2L-1\ge L+1$ and $p>L$. The bound is vacuous if there is no
such position. It follows that
\begin{align*}
 E&\le (L+1)h+2+2L(K-1)h-2F\\
  &\hspace{2em}{}-L(2K-1)h-\bigl((K-1)h-F-1\bigr)\\
  &=h+3-(K-1)h-F .
\end{align*}
Thus $K=1$ by \eqref{eq:failure}. All weights are supported on
$W$ and $U=W+W$ is a single $H$-coset.

Suppose first that $L$ is odd. If $m\le (L+1)h/2$, the divisor $h$ gives
$M_p(q,m)\le Lh\le\sum_k b(k)$. Otherwise \eqref{eq:mass} forces
$m=(L+1)h/2+1$. For \emph{each} output of minimum height the
reflection estimate \eqref{eq:mass} is now an equality. Thus its
fixed input has weight $(L+3)/2$. Let $s$ be the number of minimum outputs.
If $p\ge L+2$, their $s$ distinct fixed inputs yield at least $s-1$
outputs of height at least $L+2$ by fixing one and adding the others.
Thus
\[
 B(w)\ge Lh+(h-s)+(s-1)=(L+1)h-1=2m-3 ,
\]
contradicting \eqref{eq:failure}.

If $p=L+1$, the cap erases this extra level. Instead, at most two
outputs can be minimal. Indeed, on $W$ put $f(i)=w_i-p/2$ and let
$R_a(i)=2a-i$. For each centre $a$ of a minimum output $2a$,
equality in \eqref{eq:mass} gives
\[
                 f(a)=1,\qquad f(R_a i)=-f(i)\quad(i\ne a).
\]
Lemma~\ref{lem:three} gives $s\le2$. The divisor
$ph$ now gives $B(w)=ph-s\ge M_p(q,m)-2$. Two outputs can indeed be minimal.
For instance, at cap four on $C_3$ the profile $w=(3,3,1)$ gives
$b=(3,4,3)$ and $B(w)=10=M_4(3,7)-2$.

Now let $L=2b$ and put $Z=\{i\in W:w_i\ge b+1\}$. A nonfixed
pair contributes at most $2b$ unless it meets $Z$, and then at most
$2b+1$. The fixed index has weight at most $b+1$. This proves
$m\le bh+|Z|$. If $m\le bh$, the divisor $h$ suffices. Otherwise
$Z$ is nonempty and $S(Z)\subseteq F_{L+1}$. A translate of $Z$
lies in $H$, where the unweighted induction hypothesis applies
since $h\le q<n$. By \eqref{eq:shift},
\[
 \sum_k b(k)\ge 2bh+|S(Z)|\ge 2bh+M(h,|Z|)-2\ge M_p(q,m)-2 .
\]
We have ruled out $L\ge2$.

\section{Losses at levels one and two}\label{sec:low}

Assume $L\le1$ and $r\ge3$. At the first two levels the inclusions
used in \eqref{eq:delta} can fail on a diagonal. Set
\[
 Y=X_2,\quad y=|Y|,\quad V_2=X+Y,\quad v=|V_2|,
 \qquad z_0=u-f_1,\quad z=v-f_2 .
\]
We have $F_2\subseteq V_2\subseteq F_1\subseteq U$. Each output in
$U\setminus F_1$ is represented in $X+X$ by just one pair $(i,i)$,
with $w_i=1$. Each output in $V_2\setminus F_2$ is represented in
$X+Y$ by just one pair $(i,i)$, with $w_i=2$. Indeed, a distinct
pair would attain the relevant level, and doubling is injective.
Call $i$ the centre of the lost output. In particular $z_0\le x-y$.

\subsection{Accounting for the two losses}

Put $E_2=2(x+y)-f_1-f_2$. Then
\begin{equation}\label{eq:account}
 E=E_2-\sum_{j=3}^{r}\delta_j-\sum_{j=r+1}^p f_j ,
\end{equation}
where all subtracted terms are nonnegative by \eqref{eq:delta}.

If $z=0$, then $V_2=F_2\subsetneq U$ since $L\le1$, so $v\ge2y$ by
\eqref{eq:excess} with $c\ge1$. Hence $E_2\le t+z_0$. If also
$z_0=0$, equations \eqref{eq:account} and \eqref{eq:extra} give
the criterion \eqref{eq:criterion}, a contradiction. If $z_0>0$,
Lemma~\ref{lem:reps} gives $t\le1$, so $E_2\le1+z_0$.

If $z>0$, the unique representation in $X+Y$ gives $v\ge x+y-1$.
Using first $f_1\ge v$ and then $f_1=u-z_0$ gives
\begin{equation}\label{eq:two}
 E_2\le 2+z,\qquad
 E_2\le t+1+z-(x-y-z_0)\le t+1+z .
\end{equation}

We now count centres. If $z>0$ we use only the centres of
$V_2\setminus F_2$, even when $z_0>0$. Otherwise we use those of
$U\setminus F_1$. Denote this set by $\mathcal C$ and its size by
$Z$, so $Z=z$ or $Z=z_0$, respectively. In both cases
$E_2\le Z+2$, $\mathcal C\subseteq X\setminus X_3$, and the
doubled centres lie outside $V_3$. For every $3\le j\le r$ we have
\begin{equation}\label{eq:holes}
 \delta_j\le Z-2,\qquad Z\le x-x_j,\qquad
 \alpha_j+\beta_j\le d_j-2 .
\end{equation}
The first inequality follows from \eqref{eq:account} and $E\ge4$.
The last follows from \eqref{eq:excess} with $T=x-x_j\ge Z$.
Every centre belongs to a $D_j$-coset disjoint from $X_j$.
Otherwise its double would lie in $V_j$, by $D_j$-periodicity.

\subsection{Cosets meeting the highest input level}

Here the parameters of Lemma~\ref{lem:level} refer to $Y=X_r$.
If $c=1$, all the centres lie in the only occupied
coset $W$ disjoint from $X_r$, so $Z\le d$. If $r<p$, then
\eqref{eq:account}, \eqref{eq:delta} and \eqref{eq:extra} give
\[
 E\le d+2-2\beta-(\ell d-\beta-1)\le3 .
\]
If $r=p$, each representation of an element of $U\setminus V_r$
uses two positions in $W$. In fact any coset meeting $X_r$ would
put the entire output coset in $V_r$. Thus $g=1$ and
Lemma~\ref{lem:descent} applies.

Thus $c_r\ge2$. By \eqref{eq:delta} and \eqref{eq:holes},
$Z\ge\delta_r+2\ge d_r+2$. If $z=0$, the centres meet at least
two $D_r$-cosets. In each such coset reflection about a centre $i$,
given by $j\mapsto2i-j$, preserves the coset.
Since $2i$ is uniquely represented in $X+X$, at most one position
in each nonfixed pair can belong to $X$. At most $(d_r+1)/2$
positions of the coset are occupied. The two cosets together give
$\alpha_r\ge d_r-1$, contrary to \eqref{eq:holes}. Thus $z>0$.

\subsection{Sums of centres at level three}

Two distinct centres of second-level losses give back a sum at
level three. The relevant period is therefore $D=D_3=\stab(V_3)$,
and we now use the parameters of Lemma~\ref{lem:level} at $j=3$.
Since $L\le1$ and $r\ge3$, we have $V_3\subsetneq U$, so $c,g\ge1$.
Now $Z=z$ and every centre $i$ has weight two. Its double $2i$
lies in $U\setminus V_3$, so the whole coset $2i+D$ is disjoint
from $V_3$ by periodicity. Distinct cosets containing centres have
distinct doubles since $Q/D$ has odd order. Thus at most $g$ cosets
contain centres.

In a coset with $s\ge1$ centres, one fixed centre gives $s-1$
distinct sums of height at least $2+2-1=3$ with the others.
They lie in the doubled coset, so altogether we obtain at least
$z-g$ elements of $F_3$ outside $V_3$. As $V_3\subseteq F_3$,
\eqref{eq:excess} gives
\[
 \delta_3\ge |V_3|-2x_3+z-g\ge(c-1)d+2\beta+z-g .
\]
If $g\ge2$, then \eqref{eq:account}, \eqref{eq:two} and \eqref{eq:g}
give
\[
 E\le t+1+z-\delta_3
   \le 1+g-(g-2)(d-\alpha)-2\beta\le3,
\]
where $d-\alpha\ge2$ by \eqref{eq:holes}. This contradicts
\eqref{eq:failure}. Hence $g=1$. Since $c\ge1$ and $\beta\ge0$,
the lower bound for $\delta_3$ and \eqref{eq:holes} now give
\[
                         z-1\le\delta_3\le z-2,
\]
a contradiction. This proves \eqref{eq:weighted} for odd $q$ and $p\ge3$.

\section{The index-two step}\label{sec:even}

Let $q=2h$ and $|H|=h$. For two profiles $u,w$ on $H$ of cap $p$
and masses $x\ge y>0$ we shall prove
\begin{equation}\label{eq:split}
             |A(u)+A(w)|+B(u)\ge M_p(2h,x+y)-2 .
\end{equation}
For this reduction we assume \eqref{eq:weighted} for caps $p'=1,p$
at smaller orders $p'q'<2ph$. This assumption also suffices at
$p=2$. Throughout the section $c$ denotes a positive integer.

Indeed, $Q$ has a subgroup $H$ of index two. Translating the
profile merely permutes output indices, so the heavier part $u$
may be taken on $H$. We index the other part $w$ by $H$ as well.
Mixed pairs have distinct original indices even when the new
indices agree. Their sums lie outside $H$ and have total height
$|A(u)+A(w)|$. In $H$ the contribution $B(u)$ alone suffices by
\eqref{eq:split}. If $y=0$, induction suffices since
$M_p(2h,x)\le M_p(h,x)$.

\subsection{Estimates for the last two levels}

After passage to the period of the mixed sum, at most two more
levels will be needed to reach the target. In different output
columns they come from two input cosets with a common bound on
their total deficit. In one output column they come from two
nested sets of indices.

\begin{lemma}[Two dense profiles]\label{lem:dense}
Let $K$ be abelian of order $e$, let $d=pe<2ph$, and let $u_1,u_2$ be
profiles on $K$ of cap $p$ with masses $m_1,m_2$ satisfying
$m_1+m_2\ge d+c$, $1\le c\le d$. Then
\begin{equation}\label{eq:dense}
                  B(u_1)+B(u_2)\ge d+M_p(e,c)-2 .
\end{equation}
\end{lemma}
\begin{proof}
Each mass is at least $c$, since the other is at most $d$. If one
restricted profile has total height $d$, induction on the other
gives the result. Otherwise each has a column $k$ of height less
than $p$. Under $i\mapsto k-i$ the two heights of a nonfixed pair
sum to at most $p$.
At a fixed index twice the height is at most $p+2$, hence at most
$p+1$ for odd $p$. Put $\tau=|K[2]|$, where $K[2]=\{i:2i=0\}$.
There are at most $\tau$ fixed indices.

If $p\le2$ and $K=K[2]$, only column zero can lose height relative
to the ordinary sum and it loses at most one per profile. We may
assume $m_1\ge m_2$. Since $m_1>d/2$, the ordinary sum of the first
profile fills $K\times C_p$ by intersection with every reflection.
The second ordinary sum has size at least $M_p(e,c)$, proving the
claim in this case.

In all other cases, with $\lambda=1$ for odd $p$ and $2$ for even
$p$, we have
\[
             2m_i\le d+\lambda\tau,\qquad
             c\le\lambda\tau\le d/2 .
\]
Indeed, if $K[2]\ne K$, then $\tau\le e/2$ and $\lambda\le p$.
If $K[2]=K$, then $p\ge3$ and $\lambda\le p/2$. With
$m_1\ge m_2$ we have $d/2<m_1\le3d/4$. Thus $M_p(e,m_1)=d$
and induction gives $B(u_1)\ge d-2$.

If $m_2\le d/2$, then $m_2\ge c+d/4$, so $c\le d/4$ and
$m_2\ge2c$. A fixed positive column of height $a$ contributes at
least $a-1$ at its double and at least the height of each other
positive column at distinct translates. Hence
$B(u_2)\ge m_2-1\ge2c-1\ge M_p(e,c)$.

If $m_2>d/2$, induction gives $2d-4$ in total. For $c<d/2$ this
suffices since $2c-1\le d-2$. At $c=d/2$ both masses equal $3d/4$,
so $4\mid d$. For even $e$ the divisor $p(e/2)=d/2\le d-2$ suffices.
For odd $e$ we have $\tau=1$ and $d/2\le2$, forcing $d=4$, $e=1$
and $p=4$. Each single column then gives three sums.
\end{proof}

\begin{lemma}[Two sets of large total size]\label{lem:nested}
Let $K$ be an abelian group of order $d<2ph$, and suppose
$X,Y\subseteq K$ and $|X|+|Y|\ge d+c$, $1\le c\le d$.
Then
\[
               |S(X\cap Y)|+|X\mathbin{\widehat{+}}Y|
                        \ge d+M(d,c)-2 .
\]
\end{lemma}
\begin{proof}
Let $Z=X\cap Y$, so $|Z|\ge c$. If the mixed restricted sum is
full, cap one on $Z$ gives the claim by monotonicity. Otherwise
let $s$ be the number of missing sums.
For each missing $k$, the set $X\cap(k-Y)$ has at least $c$
elements, all solving $2i=k$ and hence belonging to $Z$. Thus $Z$
contains at least $c$ points in each of $s$ distinct cosets of
$T=K[2]$. A common translation of $X,Y$ puts the first coset at
$T$ and translates both sumsets by the same double. The ordinary
self-sum of $Z\cap T$ has size at least $M(d,c)$ by the minimum
in $K$, and restriction can remove only zero there. A fixed point
of $Z\cap T$ gives a further $s-1$ sums in distinct cosets outside
$T$ with one point of $Z$ in each remaining coset. Including the
$d-s$ mixed sums gives the claim.
\end{proof}

\subsection{The mixed period}

Let $v=|A(u)+A(w)|$ and $m=x+y$. Induction gives
$B(u)\ge M_p(h,x)-2$, so a large mixed sum already suffices.
Indeed, if $v\ge M_p(h,x)$, then \eqref{eq:scale} applies with
$m\le2x$. If $m-1\le v<M_p(h,x)$, then $M_p(h,x)\ge m$ and
$v+B(u)\ge2m-3$. It remains to treat a short mixed sum, for which
\[
                       v<M_p(h,x),\qquad v\le m-2.
\]
Let $D$ be its period, of order $d$. If $A(u)$ and $A(w)$ meet
$r$ and $s$ cosets of $D$, write $x=rd-a$ and $y=sd-b$.
Kneser's theorem gives $v\ge(r+s-1)d$. Since $d\mid v$ and
$v<m\le(r+s)d$, it follows that
\begin{equation}\label{eq:mixed}
         v=(r+s-1)d,\qquad m=v+c,\qquad c=d-a-b\ge2.
\end{equation}

By Lemma~\ref{lem:period}, with $K\le H$ of order $e$, the image
of $A(u)$ modulo $D$ is a profile $P$ on $H/K$ of mass $r$.
For $D=K\times C_p$ its cap is $1$ and it records the occupied
cosets. For $D=K\times\{0\}$ its cap is $p$ and its entries are the
maxima on the cosets. When $p=1$ take the first description.
Write $p'$ for this new cap. By \eqref{eq:scale} and its variant,
\[
              dM_{p'}(h/e,r)\ge M_p(h,x)>v .
\]
Thus $M_{p'}(h/e,r)\ge r+s$ by integrality. The new order is
$h/e$ or $ph/e$, both below $2ph$. The ordinary formula and
induction give $O(P)\ge r+s$ and $B(P)\ge r+s-2$. We claim that
\begin{equation}\label{eq:larger}
                         B(u)\ge v+J_d(c)-2,
\end{equation}
where $J_d(c)=M_p(e,c)$ for the first type and $M(e,c)$ for
the second. Each level counted by $B(P)$ will lift to $d$ positions
in $B(u)$. The target requires at most two further levels, even if
$O(P)-B(P)$ is larger. If $B(P)<r+s$, we select $r+s-B(P)$ levels
of $O(P)$ absent from $B(P)$, starting at the top of each column
used. Only repeated indices can supply these levels. Subtracting
$dB(P)$ from the right side of \eqref{eq:larger} leaves $J_d(c)-2$
positions for one selected level or $d+J_d(c)-2$ for two.
If $B(P)\ge r+s$, the bound follows from $J_d(c)\le d$.

\paragraph{Whole columns.}
Here $D=K\times C_p$. Two distinct occupied cosets have combined
mass at least $2d-a>d=pe$. For each prescribed base index in
their sum coset, reflection pairs their $e$ positions. Some
paired heights must sum to more than $p$, so that pair alone
gives height $p$. This supplies all $d$ positions for each level
of $B(P)$.

A selected extra level comes from a doubled coset. Its profile
on $K$ has mass at least $d-a\ge c$, so induction gives the
required $J_d(c)-2$ for one level. For two, the input cosets are
distinct and their combined mass is at least $2d-a\ge d+c$.
Lemma~\ref{lem:dense} applies, and translating the profiles back
places their outputs in disjoint cosets.

\paragraph{Periods on the indices.}
Here $D=K\times\{0\}$, so $d=e$. At each quotient level we count
the indices in the corresponding $K$-coset reaching it. The total deficit
of $u$ from its coset maxima is $a\le d-2$. For distinct cosets,
at most $a$ of the $d$ reflected pairs at each output index fail
to attain both maxima. Thus every index reaches the required height.

For a coset of maximum $l$ used twice, reflection about a prescribed
output pairs its $d$ positions. At $l=1$ the repeated coset
contributes no restricted level to $B(P)$. For $l\ge2$, either a
nonfixed pair has combined deficit at most one or a fixed index
attains the maximum. Otherwise every nonfixed pair costs at least
two and every fixed point at least one, giving $a\ge d$. In the
first case both heights are positive and sum to at least $2l-1$.
In the second the index of height $l$ can be repeated. Both give
at least $\min(p,2l-3)$, as required for $B(P)$.

For a selected level let a coset of maximum $l$ attain the
ordinary height $\min(p,2l-1)$ at its double. On translating
the coset to $K$, let $X$ consist of the indices of height $l$.
Then $|X|\ge d-a\ge c$, and $S(X)$ supplies positions at the top
level, even for $l=1$. Cap one on $K$ thus suffices for one level.
Two different output columns require distinct maximizing cosets.
Their sets of maxima have combined size at least $2d-a\ge d+c$,
so Lemma~\ref{lem:dense} applies at cap one.

For two selected levels in one column, the gap in \eqref{eq:b}
is exactly two. The maximizing coset already gives restricted
height at least $\min(p,2l-3)$, so $l\ge2$ and $2l-1\le p$.
Both levels therefore come from this coset. Let $Y\supseteq X$
consist of its indices of height at least $l-1$. A point outside
$Y$ costs at least two holes, whence
\[
                (d-|X|)+(d-|Y|)\le a.
\]
Thus $|X|+|Y|\ge2d-a\ge d+c$. The second level from the top
receives $X\mathbin{\widehat{+}}Y$ since $l+(l-1)-1=2l-2$, and
the top receives $S(X)$. An index in both sums contributes at
both heights, so Lemma~\ref{lem:nested} gives the required total.

This proves \eqref{eq:larger}. Since $d\mid v$ and $m=v+c$,
\eqref{eq:shift} gives $v+B(u)\ge 2v+J_d(c)-2\ge M_p(2h,m)-2$,
proving \eqref{eq:split}. This completes the even case. For odd
$n$, the prime-fibre reduction in Section~\ref{sec:weighted} now
gives cap one at the same $n$. The induction for
Theorem~\ref{prop:weights} is complete.

\subsection{Cap two and Wang's inequality}\label{sec:binary}

At cap two the third output level is unavailable even when two
distinct columns both have height two. We give a separate deduction
from Wang's odd-order result. Only the following proposition uses this input.

\begin{proposition}\label{prop:binary}
Assuming \eqref{eq:wang} for finite abelian groups of odd order,
\eqref{eq:weighted} holds also for $p=2$ and every finite $Q$.
\end{proposition}
\begin{proof}
We argue by induction on $q$. For even $q$ the index-two argument
uses cap two on smaller base groups and Theorem~\ref{prop:weights}
at cap one.
For odd $q$ let $X=\{i:w_i>0\}$, $Y=\{i:w_i=2\}$, $x=|X|$ and
$y=|Y|$, so $m=x+y$. If $Y$ is empty the result follows from
cap one on $X$ and $M(2q,x)\le M(q,x)$. Otherwise the levels are
\[
 F_1=S(X)\cup V,\qquad F_2=X\mathbin{\widehat{+}}Y,\qquad V=X+Y .
\]
If $F_2=V$, then $B(w)\ge|S(X)|+|V|$. This is the left side
of \eqref{eq:split} at \emph{cap one} with $h=q$, for which
$M_1(2q,m)=M_2(q,m)=M(2q,m)$. This application uses only the
proved cap-one bounds.

If $F_2\ne V$, a sum in $V\setminus F_2$ has just one representation
in $X\times Y$ by injectivity of doubling. Lemma~\ref{lem:reps}
and \eqref{eq:wang} give $|F_1|\ge|V|\ge m-1$ and $|F_2|\ge m-3$.
For even $m$ the divisor two costs $2m-2$, as required.

For odd $m$ we need only exclude simultaneous equality. Suppose then
that $F_1=V$ has size $m-1$ and $|F_2|=m-3$. If $X+X=V$, then
$|X+X|=m-1<2x$ since $x>y$. If $X$ meets $k$ cosets of the
period of $X+X$, Kneser's theorem and divisibility force
$|X+X|$ to be $2k-1$ times the period order. Both factors are
odd, contradicting the parity of $m-1$.
Otherwise $S(X)\ne X+X$ and \eqref{eq:wang} gives
$|S(X)|\ge2x-3$. Hence $x-y\le2$, so $x-y=1$ by parity. Every
distinct pair of $X$ now meets $Y$, giving $S(X)=F_2$ and
$m-3\ge2x-3$, impossible.
\end{proof}

\section{Arbitrary abelian groups}\label{sec:infinite}

The finite self-sum theorem is the cap-one case. Passage to an
infinite group requires a finite quotient that preserves the sums
of the given set and allows us to lift an ordinary minimizing cost.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $\Gamma$ be the subgroup generated by $A$. We have
$\mu_G(m)\le\mu_\Gamma(m)$, since every competitor in $\Gamma$
is available in $G$. If $\Gamma$ is finite we are done. Otherwise,
by the structure theorem, $\Gamma\cong T\times\Z^s$ with $T$ finite
and $s\ge1$.

Let $p$ be a prime larger than $2m$, $|T|$ and every absolute
difference of free coordinates between two points of $A$ or
between two points of $A+A$. Reduction modulo $p$ gives a homomorphism
\[
             \pi:\Gamma\longrightarrow T\times C_p^s
\]
injective on $A$ and on $A+A$. Thus $|\pi(A)|=m$,
$S(\pi(A))=\pi(S(A))$ and $|S(\pi(A))|=|S(A)|$.

Put $N=|T|p^s$. In \eqref{eq:formula} every divisor of $N$ divisible
by $p$ costs at least $p>2m-1$, so every minimizing divisor $d$
divides $|T|$. A subgroup of $T$ of order $d$ has
$\ceil{m/d}$ consecutive translates along a free generator whose
union contains at least $m$ points. Any $m$ of them have sums
in at most $2\ceil{m/d}-1$ such translates. Thus
$\mu_\Gamma(m)\le M(N,m)$, and the finite theorem gives
\[
 |S(A)|=|S(\pi(A))|\ge M(N,m)-2
               \ge \mu_\Gamma(m)-2\ge\mu_G(m)-2 . \qedhere
\]
\end{proof}

\begin{remark}
The ordinary comparison used in the introduction also follows
in infinite groups. Given two $m$-sets, apply the same construction
to the subgroup they generate, choosing the quotient injective on
their union and their sum. The finite two-set lower bound of
Section~\ref{sec:ordinary} and the lift of the minimizing divisor
give at least $\mu_G(m)$ sums.
\end{remark}

\section{Restricted sums above the density threshold}\label{sec:pair}

For $X,Y\subseteq G$ write $R(X,Y)=X\mathbin{\widehat{+}}Y$.
When $|X|+|Y|>|G|$, ordinary addition fills $G$. In this range
one can determine the restricted minimum for each pair of sizes.
The same reflection identity that handled a truncated top level in
Section~\ref{sec:reflection} rules out three missing sums.

\Needspace{9\baselineskip}
\begin{theorem}\label{thm:pair}
Let $G$ be a finite abelian group of order $n$, let $t=|G[2]|$,
and let $1\le r,s\le n$ with $c=r+s-n>0$. The minimum of
$|R(X,Y)|$ over $|X|=r$, $|Y|=s$ is $n$ if $c>t$.
For $1\le c\le t$ the minimum is $n-2$ if some odd divisor $d>1$
of $n$ satisfies, with $l=(d+1)/2$,
\begin{equation}\label{eq:criterionpair}
       \min(r,s)\ge cl,\qquad
       \bigl(c<t\quad\text{or}\quad d\mid (r-cl)\bigr) .
\end{equation}
Otherwise it is $n-1$.
\end{theorem}

Guo \cite[Section~1, Theorems~1 and~2]{Guo} noted that the
sum is full for $c>t$ and proved the lower bound $n-2$ at $c=t$,
classifying the pairs attaining it. Theorems~C and~D of the
preprint \cite{HLP} restate the results at $c=t$ with $L(G)=t$.
For $c<t$ an unused self-opposite coset allows the sizes to vary,
which accounts for the alternative in \eqref{eq:criterionpair}.

\begin{proof}
For every $k\in G$ we have $|X\cap(k-Y)|\ge c$. If $k$ is missing
from $R(X,Y)$, all these representations are diagonal, so $c\le t$.
Conversely, for $c\le t$ let $X$ be any $r$-set containing a
$c$-set $T\subseteq G[2]$. Then $Y=T\cup(G\setminus(-X))$ has
size $c+n-r=s$, and zero is missing.

If two sums are missing, a common translation by the negative of a
root of the first makes the omissions $0$ and $g\ne0$. Let
$H=\langle g\rangle$, $d=|H|$. For each coset $I$ of $H$ put
\[
               c_I=|X\cap I|+|Y\cap(-I)|-d .
\]
Since $\sum_I c_I=c>0$, some $c_I$ is positive. In each such
$I$, both $0$ and $g$ have at least $c_I$ representations in
$I\times(-I)$, necessarily diagonal. Thus $I=-I$ and there are
$a,b\in I$ with $2a=0$, $2b=g$. Now $b-a\in H$ and $g=2(b-a)$
generates $H$, so $d$ is odd. Each reflection has just one fixed
point in $I$, whence $c_I=1$.

Three omissions would give the three reflections of
Lemma~\ref{lem:three}. Indeed, after normalization let the omissions
be $0,g,g'$. Each pairwise difference has odd order by the preceding
argument. The subgroup $H'=\langle g,g'\rangle$ therefore has odd
order. Some $H'$-coset $I$ has positive excess, so again $I=-I$
and the excess is one. Let
$f(i)=\mathbf{1}_X(i)+\mathbf{1}_Y(i)-1$ on $I$. Then $\sum_I f=1$.
For each of the three sums $k$, a nonfixed pair under $i\mapsto k-i$
has combined value at most zero, since neither ordering can belong
to $X\times Y$. The fixed point has value at most one. Equality
is therefore forced throughout, contradicting
Lemma~\ref{lem:three}.

For $H=\langle g\rangle$ and $c_I=1$, the same function $f$ has
value one at both fixed points and changes sign on each nonfixed
pair. Composing the two reflections translates by $g$, so $|f|=1$
throughout $I$. Thus $X,Y$ coincide there and each has $l$ points.
Since doubling on $H$ is bijective, each self-opposite coset
contains a unique root of zero. There are $t$ such cosets and at
least $c$ have positive excess. This proves the size condition.

When $c=t$, every self-opposite coset has excess one and every
other coset has excess zero. On any of the latter, both $-(X\cap I)$
and $g-(X\cap I)$ are the complement of $Y$ in $-I$, by avoidance
and size. Thus $X\cap I$ is invariant under $g$, hence empty or
full. This proves the congruence.

\Needspace{10\baselineskip}
Conversely, any prime factor of an admissible $d$ still satisfies
\eqref{eq:criterionpair}. The size condition weakens and the
congruence, when needed, is equivalent to $d\mid 2r-c$. With
$d$ now prime and $l=(d+1)/2$, there exists $g$ of order $d$.
On each of $c$ self-opposite cosets of $\langle g\rangle$ both
sets contain exactly the points
\[
           a,\ a-g,\ \ldots,\ a-(l-1)g,\qquad 2a=0 ,
\]
where $a$ is the unique root of zero there. The index sums for
$0,g$ are the endpoints $0,d-1$, each possible only on the
diagonal.

Each remaining coset index $I$ is used once, to put all of $I$
in $X$ or all of $-I$ in $Y$, with one possible exception. If
$c<t$, we reserve a self-opposite coset for a split. There $X$
contains $a-ig$ for $0\le i<b$ and $Y$ contains $a+jg$ for
$b<j\le d$, with $0\le b\le d$. For each such pair,
$2\le j-i\le d$, and equality at $d$ uses $a$ twice. Thus the
split also avoids both sums with unequal summands.

The remaining sizes $r-cl,s-cl$ are nonnegative and sum to $n-cd$.
When $c<t$, taking $b$ to be the residue of $r-cl$ modulo $d$,
or $d$ if $r-cl=n-cd$, leaves multiples of
$d$ for the whole cosets. When $c=t$ the congruence already gives
these multiples.
\end{proof}

\begin{remark}
For a prescribed $g\ne0$, the same proof shows that $0$ and $g$
can both be omitted precisely when $c\le t$, the order $d$ of $g$
is odd and \eqref{eq:criterionpair} holds for this $d$. In the
construction simply use $g$ itself without passing to a prime divisor.
\end{remark}

\begin{corollary}\label{cor:dense}
For $n/2<m\le n$, the self-sum minimum $\widehat{\mu}_G(m)$ is
$n$ if $2m>n+t$. For $n<2m\le n+t$ it is $n-1$ if $G$ is a
$2$-group and $n-2$ otherwise.
\end{corollary}
\begin{proof}
Every self-sum is among the pairs in Theorem~\ref{thm:pair},
which gives the lower bounds and settles $2m>n+t$. Suppose now
that $n<2m\le n+t$. The roots of zero together with one member
of each remaining opposite pair form a set of size $(n+t)/2$
omitting zero under restriction.

If $n$ has an odd prime divisor $d$, the preceding construction
on the $t$ self-opposite cosets, together with one whole coset
from each remaining opposite pair, gives a single set omitting
$0,g$. Its size is $t(d+1)/2+(n/d-t)d/2=(n+t)/2$. In each
case an $m$-subset retains the omissions.
\end{proof}

\begin{corollary}\label{cor:unequal}
Let $n=|G|$ be odd and $r+s=n+1$. Then $\xi_G(r,s)=n-2$
if $\gcd(n,2r-1)>1$, and $\xi_G(r,s)=n-1$ otherwise.
\end{corollary}
\begin{proof}
Here $c=t=1$. The congruence in \eqref{eq:criterionpair} says
$d\mid 2r-1$, which also gives $d\mid 2s-1$. The size condition
follows since both multiples are positive.
\end{proof}

This size criterion also follows by counting cosets in Guo's
classification. It contradicts the unequal-size clause of
Plagne's Conjecture~9 \cite[p.~116]{PlagneII} with the suggested
cutoff $c_G=o(|G|)$. For groups without elements of order two,
that clause predicts the smaller of $r+s-2$ and the ordinary
minimum whenever $r\ne s$ and $r,s\ge c_G$. For $n=6j+3$,
$j\ge1$, the sizes $r=3j-1$ and $s=3j+5$ are both asymptotic to
$n/2$. The ordinary sum is full, so the prediction is $n-1$.
Corollary~\ref{cor:unequal} gives $n-2$ since $3\mid 2r-1$.
Bajnok \cite[preprint, p.~9]{BajnokCyclic} gave counterexamples
to the separate clause for equal exceptional sizes.

At $r+s=n$ even the ordinary sum may miss more than two elements.
For instance, two copies of the subgroup of order four in $C_8$
give just four sums, both before and after restriction.

\section{The boundary of the dense range}\label{sec:boundary}

For $r+s=n$ the ordinary minimum is $n-D$, where $D=\gcd(n,r)$.
Indeed, for a period of order $d$ the Kneser cost
$d(\ceil{r/d}+\ceil{s/d}-1)$ equals $n-d$ if $d\mid r$ and $n$
otherwise. A union of $r/D$ cosets of a subgroup of order $D$,
paired with the complement of its negative, misses that subgroup.
How many further sums can be lost on deleting the diagonal?

\Needspace{13\baselineskip}
\begin{theorem}\label{thm:boundary}
Let $G$ be a finite abelian group of order $n$, $t=|G[2]|$ and
$1\le r<n$. Put $D=\gcd(n,r)$. The minimum of $|R(X,Y)|$ over
$|X|=r$, $|Y|=n-r$ is
\[
 \begin{cases}
 n-D &\text{if }D\nmid t,\\
 n-D-2 &\text{if } D\mid t\text{ and \eqref{eq:twoextra} holds},\\
 n-D-1 &\text{otherwise},
 \end{cases}
\]
where the condition for two extra omissions is
\begin{equation}\label{eq:twoextra}
 t\ge4D,\qquad
 \min(r,n-r)\ge D(d+2)\quad\text{for some odd prime }d\mid n .
\end{equation}
In particular, for odd $n$ the minimum is $n-\max(D,2)$.
\end{theorem}

The full drop occurs in $G=C_2\times C_6$. For $T=G[2]$ let
\[
 X=T\cup\{(0,1)\},\qquad Y=X\cup\{(0,4),(1,1)\}.
\]
Here $r=5$, $s=7$, $D=1$ and $t=4$. The sum $(1,5)$ is absent
from $X+Y$, while $(0,0)$ and $(0,2)$ occur only on the diagonal.

For odd prime order the sizes are unequal, so the lower bound
$n-2$ follows from Alon, Nathanson and Ruzsa \cite[Theorem~1]{ANR}.
Li, Li and Yuan \cite[Theorem~1.1]{LLY} classify the pairs attaining
it, with the larger set listed first. For general groups, Wang
\cite[Theorem~1.3]{Wang} constructs pairs in $C_4^j$, $j\ge3$,
of total size $4^j$ with full ordinary sum and $j+1$ omissions.
They disprove the proposed bound
$\min\{|X+Y|,|X|+|Y|-1\}-2$ for an individual pair.

To bound the omissions we pass to cosets of the subgroup generated
by their differences. A single pair of pieces may have a larger
gcd than the original pair. Keeping the whole family retains the
divisibility information. Different choices of origin turn equality
of summands into a prescribed difference for each pair. In the
extreme case a common period of order $D$ then reduces the problem
to three sums, as in the example above.

\Needspace{10\baselineskip}
\begin{lemma}[Common omissions]\label{lem:common}
Let $H$ be a finite abelian group of order $h$ and let
$(A_i,B_i)$, $1\le i\le u$, be a nonempty family of pairs of subsets
with $|A_i|+|B_i|=h$. Suppose that $M\subseteq H$ and $\lambda_i\in H$
satisfy
\[
       x\in A_i,\quad y\in B_i,\quad x+y\in M
                          \quad\Longrightarrow\quad x-y=\lambda_i.
\]
Then $|M|\le D+2$, where $D=\gcd(h,|A_1|,\ldots,|A_u|)$.
For odd $h$ we have $|M|\le\max(D,2)$.
\end{lemma}
\begin{proof}
We argue by induction on $h$, assuming $|M|\ge3$ since otherwise both bounds
are immediate. A pair with one input empty contributes $0$ or $h$
to the gcd and imposes no condition. We discard such pairs. If
none remain, $D=h$ and the claim follows.

\paragraph{Passing to cosets.}
Suppose $N\subseteq M$, $|N|\ge3$, lies in $z+K$ for some
$K\le H$. For $I=a+K$ the pieces of $A_i$ in $I$ and $B_i$ in
$z-I$ have natural origins $a$ and $z-a$. In these coordinates
the sums in question form $N-z$ for every pair of pieces, and
their representations must have difference
$\delta=\lambda_i+z-2a$.

For a single pair, suppose the sizes add to more than $|K|$.
Every element of $K$ is then an ordinary sum, so $\delta\in K$.
Adding $\delta$ to the second piece and to $N-z$ turns the
difference condition into equality of summands. The resulting
restricted sum misses at least three elements, contrary to
Theorem~\ref{thm:pair}. Thus the sizes add to at most $|K|$,
and summing over $I$ forces equality for each $I$.

For simultaneous induction we retain the original two origins.
The common set is $N-z$, with a separate prescribed difference for
each pair. Where $\delta\notin K$ no such ordinary sum occurs,
so any difference in $K$ will do. In particular, if
$K=\langle M-M\rangle$ is proper we may take $N=M$. The new gcd
divides $|K|$ and each first piece size, hence $h$ and each
$|A_i|$ by summation. It therefore divides $D$, and induction gives
both bounds.

Henceforth $M-M$ generates $H$. Every retained pair represents
some member of $M$ in its ordinary sum. Otherwise $z-B_i=H\setminus A_i$
for every $z\in M$, forcing the nonempty proper set $B_i$ to be
invariant under $H$.

\paragraph{Odd order.}
For one pair we translate $B_i$ and $M$ by $\lambda_i$, so every
representation in question is diagonal. Denote the inputs by $A,B$
and the translated set again by $M$. Let
$f=\mathbf{1}_A+\mathbf{1}_B-1$, so $\sum_H f=0$. For $z\in M$
write $R_z(x)=z-x$. Each nonfixed pair has combined value at most
zero. Thus the unique fixed point cannot have negative value,
and the total deficit on nonfixed pairs is at most one. Any
negative pair is unique and has values $-1,0$.

For a represented sum $a=x+x$ we have $f(x)=1$. With
$c\in M\setminus\{a\}$ fixed, each $b\in M\setminus\{a,c\}$
gives two products sending $i$ to $a-b+c-i$. As in
Lemma~\ref{lem:three},
\[
                      R_c R_b R_a(x)=R_a R_b R_c(x).
\]
On the left $f(R_bx)=-1$. Its partner under $R_c$ has
nonnegative value, since two negative values would cost two.
Likewise $R_bR_cx$ has nonnegative value. This point is
$x+b-c\ne x$, so its partner under $R_a$ has nonpositive value.
Both final values are therefore zero. Thus $R_bx$ is the unique
negative member of the exceptional pair for $R_c$. Since
$b\mapsto R_bx$ is injective, there is at most one $b$, and
$|M|=3$.

The exceptional pair for $R_c$ forces its fixed point to have
value one. By symmetry the same holds for $R_b$. Writing
$x_z=z/2$, we can now interchange $a,b$ in the argument for $R_c$.
Uniqueness of the negative member gives $b-x_a=a-x_b$, hence
$3(b-a)=0$. This holds for every pair of the three sums.
After translating both inputs by $-x_a$, we denote the sums by
$0,b,c$. They generate $H$, an elementary three-group of rank at
most two. The three fixed points $0,-b,-c$ have value one, so
$\sum_H f=0$ excludes order three. Thus $b,c$ form a basis over
$\mathbb F_3$.

The points $b,c,b+c$ have value $-1$, being reflections of fixed
points in other centres. The remaining three points
$c-b,b-c,-b-c$ have value zero. They are the exceptional partners
of $b,c,b+c$ under $R_c,R_b,R_0$, respectively.
Two of these zero points paired under any reflection must belong
to the same input, since otherwise there would be an unequal
representation. Now $R_0$ pairs $b-c$ with $c-b$, and $R_b$ pairs
$c-b$ with $-b-c$. Thus $|A_i|$ is three or six. The argument
applies to each retained pair with its own translation and choice
of represented sum. Hence $3\mid D$, proving the odd-order bound.

\paragraph{Even order.}
Let $T=H[2]$, $\tau=|T|\ge2$ and $K=\{2x:x\in H\}$, so
$[H:K]=\tau$. For each retained pair put $P_i=\stab(A_i)$ and
$E_i=M\cap(K-\lambda_i)$. A representation of $z\in M$ requires
$2x=z+\lambda_i$, so $E_i$ contains every represented sum but
may also contain unrepresented ones. As $M-M$ generates $H$,
some $\alpha\in M$ lies outside $E_i$. Complementarity gives
$\alpha-B_i=H\setminus A_i$. Thus $P_i=\stab(B_i)$, and $z\in M$
is unrepresented precisely when $z-B_i=\alpha-B_i$, that is,
when $z\in\alpha+P_i$.

In a representation of a member of $M$, replacing $x,y$ by
$x+v,y-v$ for $v\in P_i$ preserves the sum. The difference must
also be preserved, so $2v=0$ and $P_i\le T$. Moving just $x$
shows that two distinct represented members of $M$ cannot lie
in the same $P_i$-coset.

We claim that $|E_i|\ge3$ for some $i$ implies $|M|\le D$.
Let $E=E_i$ and suppose first that $|K|$ is odd. Then every
$E_j$ equals $E$. Otherwise the two classes are disjoint, so
$E$ lies in a translate of $P_j\le T$, which meets its $K$-coset
at most once since $T\cap K=\{0\}$. For each $j$ we have
\[
             |A_j\cap I|+|B_j\cap(z-I)|=|K|
        \qquad (I\in H/K,\ z\in M).
\]
For $z\in E$ this follows from the coset argument applied to $E$,
and for $z\notin E$ from ordinary absence. Replacing $I,z$ by
$I+z'-z,z'$ leaves the second piece fixed. Thus the first piece
sizes are invariant under $M-M$ and have a common value $a_j$
for each $j$. Consequently $D=\tau D'$ with
$D'=\gcd(|K|,a_1,\ldots,a_u)$, omitting discarded pairs.
The odd-order bound for the pieces with $E$ translated into $K$
gives $3\le|E|\le D'$. The rest of $M$ lies in a translate of
$T$, so $|M|\le D'+\tau\le\tau D'=D$.

Suppose instead that $|K|$ is even. For $W=K+T$ we have
$[H:W]=|K\cap T|>1$. Since $M$ lies in the union of
$K-\lambda_i$ and $\alpha+P_i$, its image meets at most two
$W$-cosets. The differences generate $H/W$, which is therefore
cyclic and, since $K\le W$, of order two. The two classes lie in
opposite cosets. In particular every $z\in E$ is represented.

For $z\in E$ the roots of $2x=z+\lambda_i$ lie in one $W$-coset.
In the other coset $I$ there is no representation with first
summand in $I$.
The coset argument for $E$ modulo $W$ gives complementary sizes, so
\[
 A_i\cap I=I\setminus\bigl(z-(B_i\cap(z-I))\bigr).
\]
The identity for $\alpha$ holds on either coset. On $I+\alpha-z$
it uses exactly the same piece of $B_i$, hence
$A_i\cap I=(A_i\cap(I+\alpha-z))+(z-\alpha)$.
If two sums in $E$ have the same root coset, their difference
stabilizes the opposite piece, hence both translated pieces.
This puts their difference in $P_i$, impossible for distinct
represented sums. There are only two root cosets, contradicting
$|E|\ge3$.

It remains that $|E_i|\le2$ for each $i$. Then
$|M|-2\le |P_i|$ since the unrepresented sums lie in one coset.
The orders $|P_i|$ are powers of two. The smallest thus divides
each $|P_i|$, hence every $|A_i|$ as well as $h$ and $\tau$.
In particular it divides both $D$ and $\tau$, proving the bound.
\end{proof}

\subsection{When two extra omissions are possible}

The periods above belong to individual pairs. At equality we
need one period of order $D$ for both original sets. We first
find it on a pair whose projected size is odd, then use the
two represented sums of that pair to recover it on every piece.

\Needspace{10\baselineskip}
\begin{lemma}\label{lem:blocks}
Assume $|X|=r$, $|Y|=n-r$, $D=\gcd(n,r)$ and
$|M|=D+2$ for $M=G\setminus R(X,Y)$. There is a subgroup
$P\le G[2]$ of order $D$ stabilizing both $X$ and $Y$. After a
common translation of the inputs,
\[
                     M=(u+P)\ \cup\ \{0,g\},
\]
where $u+P$ is absent from $X+Y$ and $g$ has odd order greater
than one. In $G/P$ the image of $u$ has even order modulo the
subgroup generated by the image of $g$.
\end{lemma}

\begin{proof}
Let $H=\langle M-M\rangle$ and $h=|H|$. The coset argument in
Lemma~\ref{lem:common} gives pairs of pieces in $H$ after a
common change of origin for the sums. Write $D_H$ for the gcd
of $h$ and the first piece sizes. Then $D_H\mid D$ and
$D+2=|M|\le D_H+2$, so $D_H=D$. At least one pair has both
inputs nonempty, since otherwise $h\mid D$ despite $h\ge D+2$.
We index the retained pairs by $1,\ldots,v$. The odd-order
bound and the case $|E_i|\ge3$ are both impossible. Thus $h$
is even, $|E_i|\le2$ for each $i$, and the smallest $|P_i|$
is at least $D$ and divides $D$. In particular $D$ is a power
of two.

We first show that $h/D$ is even. Otherwise $D$ is the full
two-primary part of $h$, so $P_i=H[2]$ of order $D$ for every
retained pair. In each pair exactly $D$ sums are unrepresented
and fill one period coset. The other two are represented and
distinct modulo the period. The common set thus projects to
three sums in $H/H[2]$.

The projected pairs satisfy Lemma~\ref{lem:common}. Indeed, for
any representation of a projected sum, the lifts of the summands
give the desired sum up to an element of $H[2]$. Adjusting the
first lift by that element preserves membership and gives the
specified sum exactly. Its prescribed difference projects to the
required difference. Division of the group and piece sizes by
$D$ gives gcd one, contradicting the odd-order bound.

Since $h/D$ is even and $\gcd(h/D,|A_1|/D,\ldots,|A_v|/D)=1$,
some $|A_i|/D$ is odd. The power of two $|P_i|$ is divisible
by $D$ and divides $|A_i|$, so $P=P_i$ has order $D$. Returning
to the original sum coordinates, we have
$M=(\alpha+P)\cup\{\beta,\gamma\}$. For this pair the first
coset is unrepresented and $\beta,\gamma$ are represented.

Let $g=\gamma-\beta$, $u=\alpha-\beta$, and denote images modulo
$P$ by bars. The elements $\bar g,\bar u$ generate $H/P$ since
$M-M$ generates $H$. Also $g$ is a double in $H$, by the common
prescribed difference in this pair. Thus $L=\langle\bar g\rangle$
lies in the image of doubling on $H/P$, which has even index.
Consequently $(H/P)/L$ has even order and is generated by
$\bar u+L$.

\Needspace{12\baselineskip}
In $G/P$ let $\overline A,\overline B$ denote the projections
of these two pieces in their original cosets of $H/P$. Since
$\alpha+P$ is absent, $\overline B$ is the complement of
$\bar\alpha-\overline A$ in its coset. For an $L$-coset $I$
in the first coset put $a_I=|\overline A\cap I|$. The part
removed from $\bar\beta-I$ corresponds to $I+\bar u$, so
$|\overline A\cap I|+|\overline B\cap(\bar\beta-I)|$ equals
\[
                   |L|+a_I-a_{I+\bar u},
\]
where the $L$-cosets $I$ form a single cycle under translation
by $\bar u$. The cycle has even length and the sum of the $a_I$
is odd. Thus for some
$I$ we have $a_I>a_{I+\bar u}$. Both $\bar\beta$ and $\bar\gamma$
are represented in this pair of pieces by positive excess.
Adjusting lifts in the full $P$-cosets gives representations of
$\beta$ and $\gamma$ themselves. The original restriction makes
both diagonal, say $\beta=2x_\beta$ and $\gamma=2x_\gamma$.
The two first coordinates project into $I$, so
$x_\gamma-x_\beta\in\langle g\rangle+P$. Since $P\le H[2]$,
$g=2(x_\gamma-x_\beta)$ is a double in $\langle g\rangle$.
A generator of a finite cyclic group is a double in that group
precisely when the order is odd.

For any other retained pair the two sums $\beta,\gamma$ cannot
both be unrepresented, since their nonzero difference has odd
order and unrepresented sums differ by elements of $H[2]$.
As $g$ is a double in $H$, both sums belong to its possible
class $E_j$ in the common coordinates. This exhausts $E_j$.
Thus $\alpha+P$ is unrepresented in that pair as well. Its
differences give $P\le P_j$, even if $P_j$ is larger. The
discarded pieces are empty or full, so $P$ stabilizes both
$X$ and $Y$ and $\alpha+P$ is absent from $X+Y$.

Finally translation of both inputs by $-x_\beta$ gives the stated
form of $M$. The inclusion $H/P\le G/P$ preserves the order of
$\bar u$ modulo $L$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:boundary}]
For $M=G\setminus R(X,Y)$, Lemma~\ref{lem:common} applied to
one pair with difference zero gives $|M|\le D+2$. The ordinary
construction gives at least $D$ omissions. Suppose $|M|>D$.
If $D=1$ then $D\mid t$, and for $D=2$ the same follows since
$n$ is even. For $D\ge3$ we pass to $H=\langle M-M\rangle$ as in
Lemma~\ref{lem:blocks}. The gcd of the pieces divides $D$.
Thus neither the odd-order case nor the large-$E_i$ case of
Lemma~\ref{lem:common} is possible. The smallest local period
order divides both $D$ and $|H[2]|$, hence also $t$, and is at
least $|M|-2\ge D-1$. No proper divisor of $D\ge3$ is that large.
Thus $D\mid t$ is necessary.

\paragraph{One extra omission.}
Suppose $D\mid t$. Let $P\le G[2]$ have order $D$, and put
$F=G/P$, $m=n/D$, $a=r/D$. Then $1\le a<m$ and $\gcd(a,m)=1$.
For $w\ne0$ in $F$ of order $d$, the residue $b$ of $a$ modulo
$d$ satisfies $1\le b<d$. Let $A$ consist of the chain
$0,-w,\ldots,-(b-1)w$ and $(a-b)/d$ whole cosets outside
$\langle w\rangle$. There is room since $a<m$ and $d\mid m$.
For $B=F\setminus(w-A)$ the sum $w$ is absent, while a point
$x\in A$ has $-x\in B$ precisely when $x+w\notin A$, which
occurs only at $x=0$. In the full preimages, opposite elements
of $P$ coincide. Thus zero is omitted in addition to the $D$
ordinary omissions over $w$.

\paragraph{Necessity for two extra omissions.}
Suppose now that $|M|=D+2$ and use the translation and period
of Lemma~\ref{lem:blocks}. Write $F=G/P$, $m=n/D$, $a=r/D$,
and let $A,B$ be the images of $X,Y$. The two inputs are full
preimages, so $|A|=a$ and $B=F\setminus(\bar u-A)$. The subgroup
$L=\langle\bar g\rangle$ has order $d=\operatorname{ord}(g)$
since $d$ is odd and $P\le G[2]$. For $I\in F/L$ put
$a_I=|A\cap I|$. By complementarity the excess of the sizes of
$A\cap I,B\cap(-I)$ over $d$ is
\[
                       c_I=a_I-a_{I+\bar u}.
\]
Translation by $\bar u$ on $F/L$ has even order $k$. Let $T_0$
be the image of $G[2]$ in $F/L$ and call its members root cosets.
The kernel on $G[2]$ is $P$, since $L$ has odd order. Thus
$|T_0|=t/D$. It matters here that $T_0$ can be smaller than
$(F/L)[2]$. The roots of $g$ in $G$ are translates of $G[2]$
by the half of $g$ in $\langle g\rangle$, so they give the same
root cosets.

If $c_I>0$, both $0$ and $\bar g$ have representations in the
two pieces. Each lifts to the specified sum in $G$ by adjustment
in $P$, so the lifts are diagonal and $I\in T_0$. The two
reflections in the proof of Theorem~\ref{thm:pair} therefore give
$c_I=1$ and $a_I=(d+1)/2$. If $c_I=0$ and $0<a_I<d$, we again
have $I\in T_0$. Otherwise neither sum could occur even ordinarily
in the two pieces. Both $-(A\cap I)$ and $\bar g-(A\cap I)$
would be the complement of $B\cap(-I)$ in $-I$, making a proper
nonempty subset of $I$ invariant under a generator of $L$.

On a nonconstant orbit every fall is from $(d+1)/2$ to
$(d-1)/2$. Along the arc from a maximum to a minimum, every
intervening level must be crossed downwards. Hence only these
two values occur. Rises and falls are equally numerous, and each
fall or constant step starts at a root coset. At least $k/2$
members of the orbit therefore belong to $T_0$. Their differences
lie in the cyclic group generated by $\bar u+L$ and are killed
by two, so there are at most two such members. Thus $k=2$ or
$4$. For $k=2$ the orbit contributes $d$ to $a$. For $k=4$ at
least two steps must be rises, hence two are falls. The values
alternate and the contribution is $2d$.

Since $k\mid m$ and $\gcd(a,m)=1$, $a$ is odd. A nonconstant
orbit must occur, as constant orbits have even totals. Each
nonconstant orbit contributes a multiple of $d$, as do full and
empty orbits. Since $d\mid m$ and $d\nmid a$, we also need a
constant orbit of partial cosets. Every member of this orbit is
in $T_0$, forcing $k=2$ and $\bar u+L\in T_0$. Both members of
the nonconstant orbit then lie in $T_0$ as well. Hence $t/D\ge4$.
The nonconstant orbit contributes $d$ to each of $a,m-a$, and
the constant partial orbit contributes at least two to each.
Thus $\min(a,m-a)\ge d+2$, which gives \eqref{eq:twoextra} on
passing to a prime divisor of $d$.

\paragraph{Attaining two extra omissions.}
The two partial orbits just found also suffice. In the example
in $C_2\times C_6$, translation by $(1,5)$ modulo
$\langle(0,2)\rangle$ pairs cosets whose intersections with $X$
have sizes $2,1$ on one orbit and $1,1$ on the other. These account for three
and two points of $X$, respectively.

Suppose $D\mid t$ and \eqref{eq:twoextra} holds. As before let
$P\le G[2]$ have order $D$, $F=G/P$, $m=n/D$ and $a=r/D$.
For the indicated odd prime $d$ let $g\in G$ have order $d$
and $L=\langle\bar g\rangle$. The image of $G[2]$ in $F/L$ has size
$t/D\ge4$, so two elements $w,v$ of the image of $G[2]$ in $F$
are independent modulo $L$. We construct $A$ with
$B=F\setminus(w-A)$. For $x\in A$, the tests for partners in
$B$ giving $0,\bar g$ are respectively $w+x\notin A$ and
$w+x-\bar g\notin A$.

On $L$ and $w+L$ the parts of $A$ are
\[
 J=\{-j\bar g:0\le j\le(d-1)/2\},
             \qquad w+(J\setminus\{0\}),
\]
respectively. The complement rule gives the same two parts
for $B$. Each coset is self-opposite, so the two sums can arise
only within a coset, at the diagonal endpoints with index sums
$0,d-1$.

Let $b$ be the least nonnegative residue of $(a-d)/2$ modulo $d$.
Since $a$ is odd, $a\ge d+2$ and $d\nmid a$, we have $1\le b<d$
and $a=d+2b+2df$ for some integer $f\ge0$. On $v+L$ and $v+w+L$
the parts of $A$ are the corresponding translates of
\[
               \{\bar g/2+j\bar g:0\le j<b\},
\]
with the half taken in $L$. Translation by $w$ exchanges the
two intervals, so zero is absent. Only the first point of each
interval has its predecessor outside, so only that point can give
$\bar g$, and its partner is itself.

There is room for $f$ further whole orbits. Indeed, $m-a\ge d+2$
gives $m\ge2d(f+1)+2b+2$, hence $m\ge2d(f+2)$ since $2d\mid m$.
We include these $f$ orbits in $A$ and leave the rest empty. On
a full orbit both $w+x$ and $w+x-\bar g$ lie in $A$, excluding
both sums by the partner tests.

Equality in the quotient alone need not give equality in $G$.
For instance, $1$ and $3$ have the same image in $C_4/\{0,2\}$
and sum to zero in $C_4$. Here, however, for each
contributing quotient root we can choose a lift $z$ with $2z$
equal to the specified sum $0$ or $g$ in $G$. Indeed the coset
representatives $0,w,v,v+w$ lift to $G[2]$, and the half of
$\bar g$ lifts to the half of $g$ in $\langle g\rangle$.
Two lifts $z+p_1,z+p_2$ with $p_1,p_2\in P$ give the required
sum exactly when $p_1+p_2=0$. This forces $p_1=p_2$ since
$P\le G[2]$. The full preimages thus omit $0,g$ as well as
the entire coset over $w$, proving the formula.
\end{proof}

The boundary formula also settles the endpoint
of Corollary~\ref{cor:dense}. If $n=2m$, then
\[
             \widehat{\mu}_G(m)=
             \begin{cases}
                 m-1 & \text{if } m\mid t,\\
                 m   & \text{otherwise}.
             \end{cases}
\]
Indeed $D=m$ and $t\le2m$ exclude a drop of two. The two-set
minimum bounds every self-sum from below. If $m\mid t$, a
subgroup $H\le G[2]$ of order $m$ has restricted sum $H\setminus\{0\}$. Otherwise
any subgroup of order $m$ gives at most $m$ sums.

\section*{Scope of the finite checks}

The standard-library program \texttt{verify.py} enumerates nonempty
subsets for each abelian group type through order $14$. It
reconstructs prime-fibre sums for orders $2$ through $12$ using
one choice of subgroup and representatives for each group.
It checks selected column minima, including composite caps, and
tests the level and index-two arguments on finite families. For
\eqref{eq:g} the direct numerical test omits the term $-\eta$.
The program computes both two-set minima and checks the common
omission bounds through order $10$. At the boundary it also
constructs extremal pairs through order $64$ and counts their
sums directly. No proof depends on these computations.

\Needspace{15\baselineskip}
\section*{Formalization}

The accompanying Lean~4 archive \texttt{plagne-restricted-self-sum-v102-lean4.tar.gz} formalizes the twenty numbered theorems, propositions, lemmas, and corollaries of this manuscript (Theorems~\ref{thm:main}, \ref{prop:weights}, \ref{thm:pair}, and~\ref{thm:boundary}, Corollaries~\ref{cor:min}, \ref{cor:dense}, and~\ref{cor:unequal}, Propositions~\ref{prop:ordinary} and~\ref{prop:binary}, and all numbered lemmas) in Lean~4.35.0 against Mathlib via \texttt{Plagne.lean}, checked independently by Lean's kernel checker, \texttt{leanchecker-paranoid}, and \texttt{nanoda\_bin} using only the standard foundational axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}). In Section~6, Lemma~\ref{lem:dense} exposes the smaller-order weighted induction hypothesis as \texttt{CapIH} (discharged inside the index-two induction in \texttt{Plagne/Split.lean}), and Proposition~\ref{prop:binary} takes Wang's odd-order inequality as the explicit premise \texttt{WangOdd}; Theorems~\ref{thm:main}, \ref{prop:weights}, \ref{thm:pair}, and~\ref{thm:boundary} require no external premise. Remarks (Remarks~3.2, 4.2, 7.1, and~8.2) are excluded from this count and remain outside Lean, and no Lean proof depends on \texttt{verify.py}.

\section*{Author contributions and use of AI}

Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.


\begin{thebibliography}{99}
\raggedright
\setlength{\itemsep}{0.4em}
\makeatletter
\clubpenalty\@M
\@clubpenalty\clubpenalty
\widowpenalty\@M
\makeatother

\bibitem{ANR}
N.~Alon, M.~B.~Nathanson and I.~Ruzsa,
\href{https://doi.org/10.1080/00029890.1995.11990565}{Adding distinct
congruence classes modulo a prime},
\emph{Amer. Math. Monthly} \textbf{102} (1995), no.~3, 250--255.

\bibitem{BajnokCyclic}
B.~Bajnok,
\href{https://doi.org/10.1007/s10474-015-0546-1}{On the minimum size
of restricted sumsets in cyclic groups},
\emph{Acta Math. Hungar.} \textbf{148} (2016), no.~1, 228--256.
\href{https://arxiv.org/abs/1305.2141v2}{Preprint}, pp.~4 and 7--9,
Conjectures~9 and~11.

\bibitem{BajnokOpen}
B.~Bajnok,
\href{https://doi.org/10.1007/978-3-319-68032-3_2}{Open problems about
sumsets in finite abelian groups: minimum sizes and critical numbers},
in \emph{Combinatorial and Additive Number Theory II},
Springer Proc. Math. Stat. \textbf{220}, Springer, Cham, 2017,
pp.~9--23. First online January~14, 2018.
\href{https://arxiv.org/abs/1512.03038v2}{Preprint}, p.~6.

\bibitem{BajnokWalk}
B.~Bajnok,
\href{https://doi.org/10.1007/978-3-031-62166-6_2}{A walk through some
newer parts of additive combinatorics},
in \emph{Combinatorics, Graph Theory and Computing},
Springer Proc. Math. Stat. \textbf{462}, Springer, Cham, 2024,
pp.~17--33. \href{https://arxiv.org/abs/2211.01893v1}{Preprint},
p.~5, Theorem~8 and Problem~9.

\bibitem{DiasHamidoune}
J.~A.~Dias da Silva and Y.~O.~Hamidoune,
\href{https://doi.org/10.1112/blms/26.2.140}{Cyclic spaces for
Grassmann derivatives and additive theory},
\emph{Bull. London Math. Soc.} \textbf{26} (1994), no.~2, 140--146.

\bibitem{DummitFoote}
D.~S.~Dummit and R.~M.~Foote,
\href{https://www.wiley.com/en-us/abstract-algebra-3rd-edition-p-9780471433347}{\emph{Abstract
Algebra}}, 3rd ed., Wiley, Hoboken, NJ, 2004.

\bibitem{EKP}
S.~Eliahou, M.~Kervaire and A.~Plagne,
\href{https://doi.org/10.1016/S0022-314X(03)00060-X}{Optimally small
sumsets in finite abelian groups},
\emph{J. Number Theory} \textbf{101} (2003), no.~2, 338--348.

\bibitem{Guo}
S.-G.~Guo,
\href{https://doi.org/10.1016/j.disc.2009.06.028}{Restricted sumsets
in a finite abelian group},
\emph{Discrete Math.} \textbf{309} (2009), nos.~23--24, 6530--6534.

\bibitem{HLP}
Y.~Ould Hamidoune, S.~C.~L\'opez and A.~Plagne,
\href{https://doi.org/10.1016/j.ejc.2013.05.020}{Large restricted
sumsets in general Abelian groups},
\emph{European J. Combin.} \textbf{34} (2013), no.~8, 1348--1364.
\href{https://arxiv.org/abs/1305.2431v1}{Preprint}, p.~2, Theorems~C and~D.

\bibitem{Karolyi}
Gy.~K\'arolyi,
\href{https://doi.org/10.1007/BF02787556}{The Erd\H{o}s--Heilbronn
problem in Abelian groups},
\emph{Israel J. Math.} \textbf{139} (2004), no.~1, 349--359.

\bibitem{Kneser53}
M.~Kneser,
\href{https://doi.org/10.1007/BF01174162}{Absch\"atzung der
asymptotischen Dichte von Summenmengen},
\emph{Math. Z.} \textbf{58} (1953), no.~1, 459--484.

\bibitem{Kneser56}
M.~Kneser,
\href{https://doi.org/10.1007/BF01186598}{Summenmengen in
lokalkompakten abelschen Gruppen},
\emph{Math. Z.} \textbf{66} (1956), no.~1, 88--110.

\bibitem{Lev}
V.~F.~Lev,
\href{https://doi.org/10.1112/S0024610700008863}{Restricted set
addition in groups I: The classical setting},
\emph{J. London Math. Soc.} (2) \textbf{62} (2000), no.~1, 27--40.

\bibitem{LLY}
H.~Li, Y.~Li and P.~Yuan,
\href{https://arxiv.org/abs/2609.14544v1}{Critical restricted sumsets
at the boundary $|A|+|B|=p$}, arXiv:2609.14544, September~13, 2026.

\bibitem{PlagneI}
A.~Plagne,
\href{https://cervantes.erdospublish.org/archive/2006/udt.2006.1.issue-1/UDT.2006.1.00003/Plagne06.pdf}{Optimally
small sumsets in groups, I. The supersmall sumsets property, the
$\mu_G^{(k)}$ and the $\nu_G^{(k)}$ functions},
\emph{Unif. Distrib. Theory} \textbf{1} (2006), no.~1, 27--44.

\bibitem{PlagneII}
A.~Plagne,
\href{https://cervantes.erdospublish.org/archive/2006/udt.2006.1.issue-1/UDT.2006.1.00007/PlagneII06.pdf}{Optimally
small sumsets in groups, II. The hypersmall sumsets property and
restricted addition},
\emph{Unif. Distrib. Theory} \textbf{1} (2006), no.~1, 111--124.

\bibitem{Romman}
Ali Romman,
\href{https://doi.org/10.5281/zenodo.25175368}{Disproof of Bajnok's
Conjecture 9 on the minimum size of restricted double sumsets in
cyclic groups}, November~28, 2026, Zenodo 25175368.

\bibitem{Wang}
Y.~Wang,
\href{https://arxiv.org/abs/2612.06900v1}{On three conjectures of
Lev on restricted sumsets}, arXiv:2612.06900, December~4, 2026.

\bibitem{WispiCyclic}
\texttt{wispiANt},
\href{https://github.com/wispiANt/lean-proofs/tree/a6315f764567a0e1cc0e71adca265a02a86d4930/cyclic-restricted-doubling}{The
minimum size of a restricted double sum in a cyclic group},
\texttt{wispiANt/lean-proofs}, commit \texttt{a6315f7},
December~17, 2026. \texttt{Solution.lean},
\texttt{Bajnok.restricted\_minimum} and \texttt{Bajnok.romman\_minimum}.

\bibitem{WispiPlagne}
\texttt{wispiANt},
\href{https://github.com/wispiANt/lean-proofs/tree/5f9c7bc8479709ed4c59eff3b927f535d788c057/plagne-restricted-doubling}{Restricted
doubling in groups with cyclic odd part},
\texttt{wispiANt/lean-proofs}, commit \texttt{5f9c7bc},
December~23, 2026. \texttt{Plagne/Final.lean},
\texttt{Plagne.plagne\_of\_wang} and \texttt{Plagne.plagne\_oddCyclic},
and Sections~2--6 of the informal proof.

\end{thebibliography}
\end{document}